\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,booktabs,amsmath,amssymb,amsthm,mathtools}
\usepackage[expansion=false]{microtype}
\usepackage[a4paper,margin=25mm]{geometry}
\usepackage[dvipsnames]{xcolor}
\usepackage[titles]{tocloft}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,calc,positioning,fit,shapes.geometric}
\usepackage{hyperref}

\definecolor{citeblue}{RGB}{0,62,168}
\definecolor{linkred}{RGB}{168,24,36}
\definecolor{urlgreen}{RGB}{0,104,74}
\hypersetup{
    colorlinks=true,
    citecolor=citeblue,
    linkcolor=black,
    urlcolor=urlgreen,
    bookmarksnumbered=true,
    pdflang=en,
    pdftitle={Moufang geometry II: Ribbon graphs and Fourier sectors},
    pdfauthor={T. Banica and S. Pineda Montoya}
}

\definecolor{ink}{RGB}{22,46,80}
\newtheorem*{theoremA}{Theorem A}
\newtheorem*{theoremB}{Theorem B}
\newtheorem*{theoremC}{Theorem C}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{definition}[theorem]{Definition}
\theoremstyle{remark}
\newtheorem{example}[theorem]{Example}
\newtheorem{remark}[theorem]{Remark}
\ifdefined\pdfinfoomitdate
    \pdftrailerid{}
\fi

\title{Moufang geometry\\II: Ribbon graphs and Fourier sectors}
\author{T. Banica and S. Pineda Montoya}
\date{}

\begin{document}

\maketitle

\begin{abstract}
A spherical ribbon graph on $28$ vertices recognizes the associator of a binary code loop whenever its reduced form splits into blocks of dimension at most $9$. The proof uses a finite certificate and the known class count. In arbitrary dimension, agreement on all spherical graphs characterizes unitary equivalence over a tracial $C^*$-algebra. Allowing all genera recovers ordinary complex isomorphism. For central extensions with abelian quotient we recover the Fourier sectors up to permutation and bound the genus needed for truncated profiles.
\end{abstract}

\begin{figure}[!b]
\footnotesize
\raggedright
\rule{.28\textwidth}{.4pt}\par
\vspace{2pt}
\textit{2020 Mathematics Subject Classification.} 20N05 (17D05, 05C10, 20C15).\\
\textit{Key words.} Moufang loops, cubic forms, trivalent graphs, quantum isomorphism, Fourier sectors.
\end{figure}

\begingroup
\color{linkred}
\hypersetup{linkcolor=linkred}
\setlength{\cftbeforesecskip}{0pt}
\addtolength{\baselineskip}{1pt}
\tableofcontents
\endgroup

\setlength{\parskip}{2.1pt}
\section*{Introduction}
\phantomsection\addcontentsline{toc}{section}{Introduction}

Can a single graph tell us how a product fails to be associative?

Recall that a loop has a unit and each row and column of its table is a permutation. It is Moufang if
$$(xy)(zx)=(x(yz))x$$
for all $x,y,z$. By Moufang's theorem~\cite{Moufang}, $2$ elements generate a group. Thus $ab=c^{-1}$ gives $bc=a^{-1}$ and $ca=b^{-1}$. This allows us to read $a,b,c$ in cyclic order.

Take a connected trivalent graph $D$ with a cyclic order at each vertex. Label the ends of its edges by loop elements subject to
$$b=a^{-1}\ \text{across an edge }(a,b),\qquad ab=c^{-1}\ \text{at a vertex }(a,b,c)$$
and count the labelings. We call $D$ spherical if it can be drawn on the sphere in these orders without crossings.

Write $Z_f(D)$ for this count on a code loop $L_f$ in the sense of Griess~\cite{Griess}. Its elements are $\pm e_x$, of grade $x\in V=\mathbb F_2^n$. On the odd part of $\mathbb C[L_f]$, where the central sign acts by $-1$, the product $\mu$ in the corresponding orthonormal basis satisfies
$$e_xe_y=(-1)^{f(x,y)}e_{x+y},\qquad (e_xe_y)e_z=(-1)^{A(x,y,z)}e_x(e_ye_z)$$
where the binary factor $f:V\times V\to\mathbb F_2$ gives the signs. The associator $A$ is alternating trilinear. Write $A\sim A'$ for equality up to a linear change of grades.

To compare products, write $\mu\simeq_B\mu'$ if a unitary matrix $U$ with entries in a nonzero unital $C^*$-algebra $B$ satisfies
$$\mu'(U\boxtimes U)=U\mu,\qquad (U\boxtimes U)_{(i,j),(a,b)}=U_{ia}U_{jb}$$
with the entries multiplied in this order.

\begin{samepage}
\begin{theoremA}
Every spherical count depends only on the class of $A$ under $\mathrm{GL}(V)$. For $1\le n\le9$ a single spherical graph $D_{\rm sph}^+$ with $28$ vertices gives
$$Z_f(D_{\rm sph}^+)=Z_{f'}(D_{\rm sph}^+)\quad\Longleftrightarrow\quad A\sim A'\quad\Longleftrightarrow\quad\mu\simeq_{M_{2^n}(\mathbb C)}\mu'$$
for any $2$ such products on the same $V$. Allowing arbitrary finite matrix sizes gives the same test.
\end{theoremA}
\end{samepage}

On the sphere each edge grade is the difference of the grades on its $2$ faces. By summing over face labels we learn how the ranks of $A(x,-,-)$ are distributed and how their radicals meet. The finite calculation uses the classification of Hora and Pudl\'ak~\cite{HoraPudlak9}. A divisibility argument extends the test to any fixed dimension when the forms modulo their radicals split into blocks of dimension at most $9$.

What does a handle add? Join $2$ vertices by $3$ edges. Opposite cyclic orders give a sphere, identical orders a torus. For this torus graph $\Theta$ we find
$$Z_f(\Theta)=88,\qquad Z_{f'}(\Theta)=184$$
for $2$ code loops of order $16$ agreeing on every spherical graph.

In general, thicken $D$ according to the cyclic orders and cap the boundary circles by discs. Write $Z_f^{(h)}$ for the list of counts through genus $h$, with $h=\infty$ allowing all genera.

\begin{samepage}
\begin{theoremB}
For binary factors on $V$ of any fixed dimension we have
$$\begin{aligned}
 Z_f^{(0)}=Z_{f'}^{(0)}&\quad\Longleftrightarrow\quad \mu\simeq_B\mu'\ \text{for some }B\text{ with a faithful tracial state}\\
 Z_f^{(\infty)}=Z_{f'}^{(\infty)}&\quad\Longleftrightarrow\quad \mu\simeq_{\mathbb C}\mu'\quad\Longleftrightarrow\quad \mathbb C[L_f]\simeq\mathbb C[L_{f'}]
\end{aligned}$$
where the last isomorphism is one of abstract complex algebras.
\end{theoremB}
\end{samepage}

In the description of Hsu~\cite{Hsu}, the square map $P(x)=f(x,x)$ is cubic. Its second and third polars give the commutator and the associator. O'Brien and Vojt\v echovsk\'y~\cite{OV} classify code loops via $P$.

Adding a quadratic form to $P$ leaves all spherical counts unchanged. A handle can detect the change. If all unitary symmetries of $\mu$ have commuting entries, one linear combination of counts through genus $1$ recognizes its scalar isomorphism class among products agreeing on the sphere. For a common associator the same expression gives the least matrix size under this hypothesis.

Can we recover the individual Fourier sectors from counts for the whole loop? Let $L$ be a finite Moufang loop with central subgroup $Z$ and abelian group quotient $L/Z$. Each character $\chi$ of $Z$ gives a sector on which $z\in Z$ acts by $\chi(z)$. On a sector or the whole algebra put
$$B(a,b)=\frac{\operatorname{Tr}(M_{ab})}{\dim H},\qquad t(a,b,c)=B(ab,c)$$
where $H$ is the algebra in question and $M_x$ is left multiplication by $x$. Put $t$ at each vertex and contract along each edge with the inverse pairing. On the whole algebra this counts exactly the labelings above.

Write $Z_L^{(h)}$ for the full list and $w_\chi^{(h)}$ for the sector profile through genus $h$. Put
$$\mathcal P_h(L)=\big[\,w_\chi^{(h)}:\chi\in\widehat Z\,\big]$$
so we forget the names of the characters and keep the multiplicities.

\begin{samepage}
\begin{theoremC}
Fix $\#Z$ and $\#(L/Z)$. For the sphere and for unrestricted genus we have
$$Z_L^{(h)}=Z_{L'}^{(h)}\quad\Longleftrightarrow\quad \mathcal P_h(L)=\mathcal P_h(L')\qquad(h=0,\infty)$$
If each spherical profile for $L$ occurs at most $b$ times, we also have
$$Z_L^{(bg)}=Z_{L'}^{(bg)}\quad\Longrightarrow\quad\mathcal P_g(L)=\mathcal P_g(L')$$
for each integer $g\ge0$.
\end{theoremC}
\end{samepage}

What if the quotient is nonabelian? On a single nonassociative Moufang loop of order $128$ we can choose $2$ central subgroups giving isomorphic quotients but different lists of sector values on the toroidal theta graph $\Theta$. This is the smallest possible order for such a nonassociative example. Recovering the whole algebra with a genus bound independent of dimension is a separate question.

For finite groups, Mulase and Yu~\cite{MulaseYu} relate surface evaluations to representations of the surface group. Turaev~\cite{Turaev} treats cocycles via projective representations. On the sphere the order of multiplication matters because the coefficients of $U$ need not commute. Planar algebras allow composition without crossing wires, as in Jones~\cite{Jones} and, for coactions, in \cite{Banica}. Man\v cinska and Roberson~\cite{tnMR} characterized quantum isomorphism of graphs by planar tests. Cai and Young~\cite{CY} extended this to constraint systems. Young~\cite{YoungThesis} proved the planar criterion for families of complex tensors when adjoints are allowed.

The paper is organized as follows. Sections 1-4 develop the flow formula, the face sums, the prism tests and the handle calculation. Sections 5-6 study recognition of the associator. Sections 7-8 compare scalar and operator coefficients. Sections 9-10 recover the Fourier sectors. Section 11 discusses the limits of finite tests and Section 12 gives the computational checks.

\medskip
\noindent{\em Acknowledgements.} OpenAI ChatGPT and Codex assisted with the mathematical exploration, the proofs, the computer programs and the preparation of the manuscript. Anthropic Claude helped with the reports, sometimes leading to new theorems. We are very grateful to both.

\section{Binary factors and contractions}\label{sec:binary}

Let $V$ be an $n$-dimensional vector space over $\mathbb F_2$, with $n\geq 1$ and $N=2^n$. All exponents of signs are computed in $\mathbb F_2$, while the sums of signs are integers.

\begin{samepage}
\begin{definition}\label{def:factor}
A binary factor in this paper is a normalized function $f\colon V\times V\to\mathbb F_2$, so $f(x,0)=f(0,x)=0$, for which
$$(\delta f)(x,y,z)=f(y,z)+f(x+y,z)+f(x,y+z)+f(x,y)$$
is an alternating trilinear form. Set $A=\delta f$, $P(x)=f(x,x)$ and use the code loop $L_f=\mathbb F_2\times V$ with product
$$(s,x)(t,y)=(s+t+f(x,y),x+y)$$
for $s,t\in\mathbb F_2$ and $x,y\in V$.
\end{definition}
\end{samepage}

The identity is $(0,0)$, either division equation has a unique solution by solving first for the grade and then for the sign, and the inverse of $(s,x)$ is $(s+P(x),x)$. On any subspace of dimension at most $2$ the factor is a cocycle, since $A$ vanishes there. In particular every $2$ elements lie in an associative subloop. The difference of the signs of $(ab)c$ and $a(bc)$ is $A(x,y,z)$ for the corresponding grades. In passing from $(ab)(ca)$ to $(a(bc))a$ the $2$ reassociations contribute
$$A(x+y,z,x)+A(x,y,z)=A(y,z,x)+A(x,y,z)=0$$
by alternation. This verifies the Moufang identity.

For a function $P$ as above let $B_P(x,y)=P(x+y)+P(x)+P(y)$. Computation of the square of a product in the associative subloop over $\langle x,y\rangle$ gives
$$B_P(x,y)=f(x,y)+f(y,x)$$
Indeed interchanging the $2$ middle factors in $abab$ changes its sign by the right hand side. Substitution gives
$$
\begin{aligned}
B_P(x+y,z)+B_P(x,z)+B_P(y,z)
 &= (\delta f)(x,y,z)+(\delta f)(z,x,y)+(\delta f)(x,z,y)\\
 &= A(x,y,z)\end{aligned}
$$
Here alternation implies symmetry under all permutations in characteristic $2$. Thus $A=P_3$, the third polarization of $P$. If $f'$ has the same associator then $Q=P'+P$ has bilinear polarization $B_Q$, and hence is quadratic, allowing a linear part. One can subtract $\sum_{i<j} B_Q(e_i,e_j)x_i x_j$ in coordinates to leave an additive function. The same argument one degree higher, first subtracting $\sum_{i<j<k} A(e_i,e_j,e_k)x_i x_j x_k$ from $P$, shows that $P$ has degree at most $3$.

\medskip
\noindent\textit{The bilinear form and the cyclic convention.} Write $d_a$ for the standard basis vector of $\mathbb C[L_f]$ indexed by $a\in L_f$, and extend $d_a d_b=d_{ab}$ bilinearly. Let $M_u$ denote left multiplication by $u$. We use the intrinsic form and product tensor
$$B(u,v)=\frac{1}{2N}\operatorname{Tr}(M_{uv}), \qquad t(u,v,w)=B(uv,w)$$
For $a\ne 1$ left translation by $a$ has no fixed point by right cancellation. Thus $B(d_a,d_b)=\mathbf 1_{b=a^{-1}}$. In particular $B$ is symmetric and nondegenerate and its inverse matrix in this basis is the same permutation matrix. The tensor entry $t(d_a,d_b,d_c)$ is $\mathbf 1_{c=(ab)^{-1}}$. For grades $u,v,w$ the entry can be nonzero only if $u+v+w=0$, and in that case the $3$ signs must sum to
$$\tau_f(u,v,w)=f(u,v)+P(w)$$
Since $0=A(u,v,w)=f(v,w)+P(w)+P(u)+f(u,v)$, we have $\tau_f(u,v,w)=\tau_f(v,w,u)$. A reversal changes $\tau_f$ by $B_P(u,v)$. The distinction between rotation and reversal will matter even for a graph with just $2$ vertices.

Let $D$ be a connected trivalent multigraph with at least one vertex and a cyclic order on the $3$ incident half-edges at each vertex. A loop has $2$ incidences. The cyclic orders specify an orientable ribbon surface by thickening the vertices to discs and attaching untwisted bands for the edges. Cap its boundary components by discs to obtain a closed oriented surface $\Sigma_D$. The faces are the capping discs. Write $v_D,e_D,s_D$ for the numbers of vertices, edges and faces, and put
$$b=e_D-v_D+1,\qquad g=g(\Sigma_D),\qquad b=s_D-1+2g$$
The last equality is Euler's formula. Planarity throughout means $g=0$ for these cyclic orders.

At every vertex put a copy of $t$ in its cyclic order and along every edge contract with $B^{-1}$. Denote this unnormalized scalar by $Z_f(D)$. Equivalently assign an element of $L_f$ to each half-edge, require inverse elements across an edge, and require the product of the first $2$ elements at a vertex to be the inverse of the third. The number of such assignments is $Z_f(D)$ because every matrix entry used is zero or one. For disconnected diagrams the values multiply, and an isolated circle with no vertices has value $2N$.

This is a partition function with a local weight at each vertex. For the invariant theory of vertex models see Draisma, Gijswijt, Lov\'asz, Regts and Schrijver~\cite{DGLRS}. The feature of our model is the cyclic order. Reversing just one vertex can change both the local weight and the genus.

\medskip
\noindent\textit{Eliminating the central signs.} Write $\mathcal F(D,V)$ for the space of grade flows, assigning $u_j\in V$ to each edge $j$ so that the $3$ grades at every vertex sum to zero. At a vertex $p$ list these as $u_{p,1},u_{p,2},u_{p,3}$ in cyclic order. Define
$$
\begin{aligned}
 \Phi_f(u)&=\sum_{p}\tau_f(u_{p,1},u_{p,2},u_{p,3})+
                       \sum_{j}P(u_j),\\
W_f(D)&=\sum_{u\in\mathcal F(D,V)}(-1)^{\Phi_f(u)}
\end{aligned}
$$
where $W_f$ is the signed count of the flows.

\begin{samepage}
\begin{theorem}[Flow formula]\label{thm:flow}
For each connected diagram as above,
$$Z_f(D)=2^b\#\{u\in\mathcal F(D,V):\Phi_f(u)=0\} =2^{b-1}\bigl(N^b+W_f(D)\bigr)$$
Both $\Phi_f$ and $W_f$ are independent of the choice of lifts of the grades to the loop.
\end{theorem}
\end{samepage}

\begin{proof}
Fix an orientation for each edge and take its initial sign as a variable. The terminal sign is this variable plus $P(u_j)$. Substitution in the triangle identity gives a linear system over $\mathbb F_2$ with one row per vertex. The column of each nonloop edge has a one at each endpoint and the column of each loop vanishes. The row sum is zero. The columns of any spanning tree are independent by successive removal of leaves, so the incidence matrix $M$ satisfies
$$\operatorname{rank} M=v_D-1,\qquad \dim\ker M=e_D-v_D+1=b$$
over $\mathbb F_2$. Acting on grades it thus has kernel of size $N^b$.

The right hand side of the sign system sums to $\Phi_f(u)$, since the terminal incidence of each edge contributes its $P$ term once. The single consistency condition is therefore $\Phi_f(u)=0$. There are $2^b$ solutions when it holds. Summation and the identity $2\mathbf 1_{a=0}=1+(-1)^a$ give the formula. Changing the section by a function $h\colon V\to\mathbb F_2$ with $h(0)=0$ adds $h(u)+h(v)+h(u+v)$ to $f(u,v)$ and leaves $P$ fixed. Every edge contributes its change twice to the sum of vertex terms, even when both incidences are at one vertex.
\end{proof}

\section{Planar diagrams as face sums}\label{sec:planar}

The dual cell decomposition of $\Sigma_D$ has one vertex for each face of $D$ and one oriented triangular cell for each vertex of $D$. Orient its triangular boundaries consistently with the prescribed orders. The vertices of a triangle may coincide, and boundary edges are counted with their multiplicities. A flow is precisely a $V$-valued cellular $1$-cocycle on the dual decomposition, because the sum on every triangular boundary vanishes.

\begin{samepage}
\begin{theorem}[Planar face formula]\label{thm:planar}
Suppose $g=0$. Choose a face $o$ and assign $x_o=0$. For a vertex $p$ let $a_p,b_p,c_p$ denote the $3$ incident faces in cyclic order, with repetitions. Then
$$W_f(D)=\sum_{(x_a)_{a\ne o}\in V^{s_D-1}} (-1)^{\sum_{p} A(x_{a_p},x_{b_p},x_{c_p})}$$
In particular the entire planar family depends, at fixed $N$, only on the linear equivalence class of $A$. Every quadratic change of the square function is invisible to these diagrams.
\end{theorem}
\end{samepage}

\begin{proof}
Assign to a dual edge between faces $a,b$ the grade $x_a+x_b$. This produces a flow since each potential occurs twice on a triangle. The dual graph is connected, so the normalization $x_o=0$ makes this map injective. Its domain has size $N^{s_D-1}=N^b$ by planarity, the number of flows. This also treats bridges, for which the dual edge is a loop and the prescribed grade is zero.

For potentials $x,y,z$ in boundary order set $u=x+y$, $v=y+z$, $w=z+x$. Put $H(x,y)=f(x,x+y)$. From $A(x,u,u)=0$ one obtains
$$H(x,y)+H(y,x)=P(x+y)$$
Expansion of the coboundary at $(x,u,v)$ gives
$$A(x,y,z)=A(x,u,v)=f(u,v)+f(y,v)+f(x,w)+f(x,u)$$
Use $f(x,w)+P(w)=f(z,w)$ to obtain the local identity
$$\tau_f(u,v,w)=A(x,y,z)+H(x,y)+H(y,z)+H(z,x)$$
The $2$ traversals of any edge are opposite. Their $H$ terms sum to its $P$ term, cancelling the separate edge contribution in the phase formula. This argument uses incidences, so it remains valid for repeated faces or an edge traversed twice by one triangle. The result follows by summing. A simultaneous invertible linear substitution in all potentials proves the equivalence assertion. Finally any quadratic $Q$ with $Q(0)=0$ has a bilinear refinement $F(x,x)=Q(x)$, obtained by taking diagonal coefficients for the linear terms and upper triangular coefficients for the squarefree quadratic terms. Replacing $f$ by $f+F$ leaves $A$ unchanged.
\end{proof}

\begin{samepage}
\begin{corollary}\label{cor:additive}
For a planar diagram put $J_D(A)=N^{-b}W_f(D)$. Then
$$J_D(A_1\oplus A_2)=J_D(A_1)J_D(A_2),\qquad J_D(0)=1$$
where each sum is normalized using the size of its own grade space.
\end{corollary}
\end{samepage}

\begin{proof}
For $V=V_1\oplus V_2$ and $A=A_1\oplus A_2$ the face assignments split into independent assignments on the $2$ summands and the exponent is the sum of their exponents. The normalization also factors. If the form vanishes every sign is positive.
\end{proof}

\section{Contraction ranks from prisms}\label{sec:prisms}

For $x\in V$ let $A_x(y,z)=A(x,y,z)$, let $R_x$ be its radical, and write $r_x=n-\dim R_x$. The alternating bilinear form $A_x$ has even rank, by splitting off a nonsingular plane whenever the form is nonzero. Also $x\in R_x$. Consequently
$$r_x\in\{0,2,\ldots,2h\},\qquad h=[(n-1)/2]$$
Indeed $r_0=0$ and for $x\ne0$ the rank is at most $n-1$.

For $\ell\ge3$ let $\mathcal P_\ell$ be the $\ell$-gonal prism with its spherical rotation system. Its dual is the bipyramid with $2$ poles and an equator of length $\ell$, so $b=\ell+1$. Define $S_j=\sum_{x\in V}2^{-jr_x}$ for $j\ge0$.

\begin{samepage}
\begin{theorem}[Prism inversion]\label{thm:prism}
The Walsh sums of the prisms are
$$W_f(\mathcal P_{2j+1})=N^{2j+1}S_j\quad(j\ge1), \qquad W_f(\mathcal P_{2j})=N^{2j}S_{j-1}\quad(j\ge2)$$
Given $n$, the $h$ scalars $Z_f(\mathcal P_{2j+1})$, $1\le j\le h$, recover all multiplicities $m_i=\#\{x:r_x=2i\}$ for $0\le i\le h$. They therefore determine the values of every prism.
\end{theorem}
\end{samepage}

\begin{proof}
Fix the first pole at zero and label the second by $x$. Let the equatorial labels be $y_1,\ldots,y_\ell$, with $y_{\ell+1}=y_1$. Only triangles at the second pole contribute, with total exponent $\sum_i A(x,y_i,y_{i+1})$. Thus, for the real symmetric matrix $K_x(y,z)=(-1)^{A_x(y,z)}$ indexed by $V$,
$$W_f(\mathcal P_\ell)=\sum_x\operatorname{Tr}(K_x^\ell)$$
Summing an additive character over $V$ gives
$$(K_x^2)(y,z)=N\mathbf 1_{y+z\in R_x}, \qquad K_x^3=N(\#R_x)K_x=N^2 2^{-r_x}K_x$$
For the first identity a nontrivial character sums to zero by a translation changing its sign. The second follows because the rows of $K_x$ agree throughout a coset of $R_x$. Since the diagonal of $K_x$ is one and that of $K_x^2$ is $N$, the traces of $K_x$ and $K_x^2$ are $N$ and $N^2$. Iterating the recurrence proves both formulas.

From Theorem~\ref{thm:flow} and the odd prism formula we know $S_1,\ldots,S_h$. In addition $S_0=N$. Thus the equations
$$S_j=\sum_{i=0}^h m_i(4^{-i})^j\qquad(0\le j\le h)$$
form a Vandermonde system on distinct rational nodes. Explicitly, if
$$
\prod_{\substack{0\le q\le h\\q\ne i}}
 \frac{T-4^{-q}}{4^{-i}-4^{-q}}=\sum_{j=0}^h c_{ij}T^j,
 \qquad\text{then}\qquad m_i=\sum_{j=0}^h c_{ij}S_j
$$
When $h=0$ the empty product gives $m_0=N$.
\end{proof}

\begin{samepage}
\begin{remark}\label{rem:tetrahedron}
The first moment also comes from the spherical tetrahedron $K_4$. With one face potential fixed at zero, just one triangle in the dual contributes. Summing over $z$ gives
$$W_f(K_4)=\sum_{x,y,z}(-1)^{A(x,y,z)} =N\sum_x \#R_x=N^2 S_1$$
Hence $W_f(K_4)=N^3$ exactly when $A=0$, since each $2^{-r_x}\le1$ with equality exactly at rank zero. More generally $m_0$ is the size of the radical of $A$. Prism inversion recovers its dimension $\log_2 m_0$.
\end{remark}
\end{samepage}

\section{Handles and quadratic refinements}\label{sec:handles}

A flow need not be a difference of face potentials when $g>0$. For an oriented closed walk in the dual graph its period is the sum of its edge grades. The triangle equations make this depend only on the homology class modulo $2$. We obtain a linear map
$$\rho_u\colon H_1(\Sigma_D,\mathbb F_2)\to V$$
Choose a symplectic basis $a_1,b_1,\ldots,a_g,b_g$ for the intersection form. Write $s_i=\rho_u(a_i)$ and $t_i=\rho_u(b_i)$.

\begin{samepage}
\begin{theorem}[Handle formula]\label{thm:genus}
Suppose $f,f'$ have the same alternating associator, and put $F=f'+f$ and $Q(x)=F(x,x)$. Then
$$\Phi_{f'}(u)+\Phi_f(u)=\sum_{i=1}^g B_Q(s_i,t_i)$$
The right hand side is independent of the symplectic basis. In particular linear changes of $P$ leave all the contractions unchanged in every genus.
\end{theorem}
\end{samepage}

\begin{proof}
The left hand side is $\Phi_F(u)$ by linearity and $\delta F=0$. Thus $G=L_F$ is an associative group with central kernel $\mathbb F_2$ over $V$. $2$ elements with grades $x,y$ have commutator of sign $F(x,y)+F(y,x)=B_Q(x,y)$ and grade zero. This formula is independent of the $2$ chosen lifts.

By the sign count in Theorem~\ref{thm:flow}, $\Phi_F(u)=0$ if and only if the dual oriented edges can be labeled by lifts in $G$ with inverse labels on reversals and ordered product one around every triangle. This is equivalent to the existence of a lift of the holonomy homomorphism $\pi_1(\Sigma_D)\to V$ to a homomorphism $\pi_1(\Sigma_D)\to G$. In one direction take products along closed walks. The ordered triangle equations give the relations of the cellular presentation of $\pi_1$.

For the converse choose a rooted spanning tree of the dual graph. For each dual vertex $p$ let $w_p$ be the sum of grades along the tree path $\gamma_p$ from the root to $p$, and choose any lift $h_p$ of $w_p$ in $G$. Given a lifted homomorphism $\widetilde\rho$, assign to an edge $j$ from $p$ to $q$ the label
$$h_p^{-1}\,\widetilde\rho([\gamma_p j\gamma_q^{-1}])\,h_q$$
It projects to $w_p+(w_p+u_j+w_q)+w_q=u_j$, reverses by inversion, and telescopes around every triangular boundary to the identity. This construction allows loops and repeated edges.

Use first the standard generators of a genus $g$ surface, whose sole relation is the product of their $g$ commutators. For arbitrary lifts $\widetilde s_i,\widetilde t_i$ of the periods this condition reads
$$\prod_{i=1}^g [\widetilde s_i,\widetilde t_i]=1\quad\Longleftrightarrow\quad\sum_{i=1}^g B_Q(s_i,t_i)=0$$
by the commutator calculation in $G$. The $2$ sides of the proposed formula are bits with identical zero sets and are therefore equal. Finally $\sum_i a_i\wedge b_i$ in $\bigwedge^2 H_1(\Sigma_D,\mathbb F_2)$ is intrinsic. In coordinates its alternating coefficient matrix is the inverse of the intersection matrix, which is invariant under symplectic basis changes. Evaluating $B_Q$ on its image under $\bigwedge^2\rho_u$ gives the same formula in every symplectic basis.
\end{proof}

\begin{samepage}
\begin{corollary}[The associative specialization]\label{cor:associative}
If $A=0$ and $r=\operatorname{rank} B_P$, then
$$W_f(D)=N^b 2^{-gr},\qquad Z_f(D)=2^{b-1}N^b(1+2^{-gr})$$
for every connected diagram of genus $g$ and cycle rank $b$.
\end{corollary}
\end{samepage}

\begin{proof}
Compare with the zero factor in Theorem~\ref{thm:genus}. Every list of $2g$ periods in $V$ occurs, since any assignment to the standard surface generators respects their commutator relation in the abelian group $V$. The spanning-tree construction above applied directly in $V$ realizes the assignment on edges. $2$ flows with equal periods differ by a potential, obtained by integrating their difference from a fixed root. Thus each list occurs $N^{s_D-1}$ times. The signed sum for a single handle is
$$\sum_{x,y}(-1)^{B_P(x,y)}=N\#\operatorname{rad} B_P=N^2 2^{-r}$$
by character orthogonality. The independent sums over the $g$ handles give the claim.
\end{proof}

\section{Recovering joint radical counts}\label{sec:joint}

Following Hora and Pudl\'ak~\cite{Hora,HoraPudlak}, write the radical polynomial as
$$\sum_{x\in V} X^{r_x}Y^{n-r_x} =\sum_{i=0}^h m_i X^{2i}Y^{n-2i}$$
Thus Theorem~\ref{thm:prism} recovers a classical invariant directly from spherical contractions.

\begin{samepage}
\begin{corollary}\label{cor:small}
For fixed $1\le n\le7$ write $Z_f^{(0)}$ for the full list of spherical contractions. Then
$$\big(Z_f(\mathcal P_{2j+1})\big)_{j=1}^h=\big(Z_{f'}(\mathcal P_{2j+1})\big)_{j=1}^h \quad\Longleftrightarrow\quad Z_f^{(0)}=Z_{f'}^{(0)}\quad\Longleftrightarrow\quad A\sim A'$$
where $\sim$ denotes equivalence under a linear change of variables. We use both notations in all dimensions.
\end{corollary}
\end{samepage}

\begin{proof}
The radical polynomial distinguishes the linear equivalence classes of alternating trilinear forms over $\mathbb F_2$ through dimension $7$ \cite{HoraPudlak}. Apply Theorems~\ref{thm:prism} and~\ref{thm:planar}.
\end{proof}

There is a way to keep track of several ranks simultaneously. In the dual triangulation replace an edge with endpoints $a,b$ by $2$ parallel edges bounding a digon. Cone the digon at a new vertex $c$, then subdivide one of the $2$ resulting triangles by joining an interior vertex $d$ to all $3$ corners. This inserts $4$ triangles. To repeat the operation, use one of the $2$ boundary edges of the digon.

\begin{samepage}
\begin{proposition}\label{prop:joint}
Spherical contractions determine, for $0\le i,j,k\le h$, the numbers
$$T_{ijk}=\#\{(x,y)\in V^2:y\in R_x,\ (r_x,r_y,r_{x+y})=(2i,2j,2k)\}$$
They also determine the corresponding counts without the condition $y\in R_x$.
\end{proposition}
\end{samepage}

\begin{proof}
Use the same letters for vertices and their potentials. The sum of the $4$ new triangle exponents is
$$A(a,b,c)+A(a,b,d)+A(b,c,d)+A(c,a,d)=A(a+b,a+c,a+d)$$
Consequently the sum over $c,d$, at fixed endpoints, multiplies the old weight by $N\#R_{a+b}=N^2 2^{-r_{a+b}}$. All other triangle terms are unchanged. This local construction preserves the sphere, and the dual of the resulting triangulation is a connected trivalent diagram.

Start from a tetrahedral sphere with potentials $0,x,y,z$. Make $p,q,s$ insertions respectively along the edges joining $0$ to $x$, $0$ to $y$, and $x$ to $y$. The sum over $z$ of the original weight $(-1)^{A(x,y,z)}$ gives $N\mathbf 1_{y\in R_x}$. Thus the new Walsh sum divided by $N^{1+2(p+q+s)}$ is
$$\sum_{i,j,k=0}^h T_{ijk}\,(4^{-i})^p(4^{-j})^q(4^{-k})^s$$
Vary $p,q,s$ independently from zero to $h$ and apply the Vandermonde inversion of Theorem~\ref{thm:prism} in each variable. For the unrestricted counts start with $2$ triangles glued along their entire boundary to form a sphere with potentials $0,x,y$. Their weight is one, and the divisor is now $N^{2(p+q+s)}$.
\end{proof}

\begin{samepage}
\begin{remark}[A separation in dimension $8$]\label{rem:eight}
The joint counts give a strict improvement over the prism family. Write $[ijk]=e_i^*\wedge e_j^*\wedge e_k^*$ in the standard dual basis. Consider
$$
\begin{aligned}
 A  &=[278]+[138]+[246]+[156]+[235],\\
A' &=[378]+[368]+[136]+[468]+[147]+[258]\end{aligned}
$$
These are realized by summing the factors $x_i x_j y_k+x_i x_k y_j+x_j x_k y_i$ over the displayed triples, since each such term has coboundary $[ijk]$ by expansion. Both forms have $(m_0,m_1,m_2,m_3)=(1,3,76,176)$. Their rank-$2$ vectors are the nonzero elements of $\langle e_4,e_7\rangle$ and $\langle e_2,e_5\rangle$, respectively. For reproducibility the following finite calculation gives the histogram and the rank-$2$ set. All matrix additions are binary.
\begin{verbatim}
for x in {0,1}^8:
    M = zero matrix of size 8 by 8
    for each listed triple and each permutation (a,b,c) of it:
        M[b,c] += x[a]
    r = 0
    for column j from 1 to 8:
        if no row i > r has M[i,j] = 1: continue
        choose the first such i and swap rows i and r+1
        r = r+1
        for each row k > r with M[k,j] = 1: row[k] += row[r]
    increment the count for r and record x if r = 2
\end{verbatim}
Indeed $M$ before elimination represents the contraction at $x$, and the number of pivots is its rank. The condition that $x,y,x+y$ all have rank $2$ selects the $6$ ordered bases of the indicated plane. The distinction is
$$\begin{aligned}
A(e_4,e_7,-)&=0 &\quad &\Longrightarrow\quad T_{111}(A)=6\\
A'(e_2,e_5,-)&=e_8^* & &\Longrightarrow\quad T_{111}(A')=0
\end{aligned}$$
since the wedge of each ordered basis is the same on its plane. The $2$ forms agree on every prism and are distinguished by spherical diagrams in Proposition~\ref{prop:joint}.
\end{remark}
\end{samepage}

\medskip
\noindent\textit{A single spherical test through dimension $8$.} Let $D_{\rm sph}$ be dual to the doubled triangle with one digon insertion, as in Proposition~\ref{prop:joint}, along each of its $3$ original edges. The resulting trivalent diagram has $2+3\cdot4=14$ vertices.

\begin{samepage}
\begin{theorem}\label{thm:single}
For $2$ factors in fixed dimension $1\le n\le8$ we have
$$Z_f(D_{\rm sph})=Z_{f'}(D_{\rm sph})\quad\Longleftrightarrow\quad A\sim A'\quad\Longleftrightarrow\quad Z_f^{(0)}=Z_{f'}^{(0)}$$
so the single $14$-vertex graph decides equality on all spherical diagrams.
\end{theorem}
\end{samepage}

\begin{table}[!t]
\centering \setlength{\belowcaptionskip}{5pt} \caption{A certificate for Theorem~\ref{thm:single}. Each string $ijk$ denotes $[ijk]$ in Remark~\ref{rem:eight}. Entries in a row are added over $\mathbb F_2$.}\label{tab:single}
\small \setlength{\tabcolsep}{4pt}
\begin{tabular}{|l|rrrr|r|}\hline
Support & $m_0$ & $m_1$ & $m_2$ & $m_3$ & $J$\\
\hline
\texttt{145 178 234 238 258 357 368 467} & 1 & 0 & 7 & 248 & 414304 \\
\texttt{127 137 158 235 246 256 267 348 467} & 1 & 0 & 21 & 234 & 496348 \\
\texttt{123 125 134 157 268 378 456} & 1 & 0 & 35 & 220 & 598048 \\
\texttt{147 156 237 248 345 458 578} & 1 & 1 & 30 & 224 & 636928 \\
\texttt{134 158 167 236 378 456} & 1 & 1 & 30 & 224 & 647296 \\
\texttt{123 126 148 168 257 358 456 467} & 1 & 0 & 49 & 206 & 712924 \\
\texttt{125 138 147 237 238 248 346} & 1 & 5 & 10 & 240 & 813184 \\
\texttt{123 148 267 358 457} & 1 & 1 & 58 & 196 & 885040 \\
\texttt{148 157 256 346 367 378} & 1 & 1 & 58 & 196 & 890224 \\
\texttt{138 167 246 248 256 346 578} & 1 & 0 & 63 & 192 & 912256 \\
\texttt{126 178 345 368 467} & 1 & 2 & 53 & 200 & 940768 \\
\texttt{128 157 236 458 468} & 1 & 3 & 76 & 176 & 1305088 \\
\texttt{134 138 147 234 278 356} & 1 & 3 & 76 & 176 & 1372480 \\
\texttt{128 167 245 356 578} & 1 & 3 & 76 & 176 & 1388032 \\
\texttt{127 135 148 367 457} & 1 & 7 & 56 & 192 & 1636864 \\
\texttt{125 248 347 568} & 1 & 6 & 89 & 160 & 1945024 \\
\texttt{123 156 234 246 345 367} & 2 & 2 & 60 & 192 & 2176000 \\
\texttt{124 235 358 678} & 1 & 9 & 102 & 144 & 2593600 \\
\texttt{148 257 268 347} & 1 & 9 & 102 & 144 & 2702464 \\
\texttt{247 256 345 378 468} & 2 & 0 & 126 & 128 & 2847616 \\
\texttt{135 167 236 278} & 2 & 6 & 152 & 96 & 4715008 \\
\texttt{128 235 247 456} & 1 & 19 & 108 & 128 & 5254144 \\
\texttt{138 156 258 678} & 2 & 14 & 112 & 128 & 6000640 \\
\texttt{136 234 578} & 1 & 22 & 121 & 112 & 6213760 \\
\texttt{123 156 234 246 345} & 4 & 0 & 252 & 0 & 11290624 \\
\texttt{125 234 478} & 2 & 26 & 164 & 64 & 11373568 \\
\texttt{137 146 457} & 4 & 28 & 224 & 0 & 22773760 \\
\texttt{156 478} & 4 & 56 & 196 & 0 & 36966400 \\
\texttt{124 238 256} & 2 & 126 & 0 & 128 & 78254080 \\
\texttt{368 567} & 8 & 120 & 128 & 0 & 133955584 \\
\texttt{567} & 32 & 224 & 0 & 0 & 796917760 \\
$0$ & 256 & 0 & 0 & 0 & 17179869184 \\ \hline
\end{tabular}
\end{table}

\begin{proof}
The unrestricted calculation in Proposition~\ref{prop:joint} yields
$$J(A):=\sum_{x,y\in V} 2^{18-r_x-r_y-r_{x+y}} =2^{18} N^{-6} W_f(D_{\rm sph})$$
Here $18$ is $3$ times the maximal possible contraction rank in dimension $8$. By Theorem~\ref{thm:flow}, $Z_f(D_{\rm sph})$ determines $J(A)$ since $b=8$. The converse implication from equivalence of associators follows directly from Theorem~\ref{thm:planar}.

There are $32$ classes of alternating trilinear forms in dimension $8$, including the zero form, by the classification of Hora and Pudl\'ak~\cite{HoraPudlak,HoraPudlak9}. Adjoining one radical direction gives precisely the zero form and the $31$ nonzero degenerate classes in dimension $9$. Indeed, choosing a complement to the radical splits a form into its induced form on the quotient and a zero form on the radical. Thus adjoining a fixed number of radical directions preserves and reflects equivalence.

The certificate lists $32$ forms in dimension $8$ with distinct values of $J$, so these exhaust the classes. To check the finite calculation, use the pivot procedure in Remark~\ref{rem:eight} for each of the $256$ vectors, retaining $q[x]=2^{6-r_x}$. Then sum $q[x]q[y]q[x+y]$ over all $256^2$ ordered pairs, including zero and coincident vectors. This reproduces the last column with integer arithmetic. The accompanying script \texttt{planar8.py} implements the calculation. For smaller $n$, adjoining $8-n$ radical directions multiplies $J$ by $2^{2(8-n)}$, since the contraction ranks are unchanged and each pair acquires this many lifts. The result in dimension $8$ therefore applies.
\end{proof}

\medskip
\noindent\textit{A spherical test through dimension $9$.} One more construction gives a single test in dimension $9$. Write
$$q(x)=\#R_x,\qquad u(x)=\sum_{y\in V} q(y)q(x+y),\qquad I(A)=\sum_{x\in V}\sum_{y\in R_x} q(x)u(y)u(x+y)$$
Thus $u$ is the ordinary additive convolution of $q$ with itself.

Call the $4$-triangle insertion of Proposition~\ref{prop:joint} the first insertion. For a second insertion along an edge $ab$, open a digon and cone it at a new vertex $c$. Apply the first insertion along each of $ac$ and $bc$. This adds $10$ triangles in total. Take the tetrahedral sphere with vertices $o,p,s,t$ and apply the first insertion along $op$ and the second along both $os$ and $ps$. Denote the dual trivalent diagram by $D_{\rm sph}^{+}$. It has $4+4+10+10=28$ vertices and $b=15$.
\begin{figure}[htbp]
\centering
\begin{tikzpicture}[scale=.93, font=\footnotesize, line join=round,
 dot/.style={circle,inner sep=1.45pt,fill=ink},edge/.style={draw=ink,thick}, edA/.style={draw=citeblue,very thick},edB/.style={draw=urlgreen,very thick}]
\begin{scope}
\coordinate (a) at (0,0);\coordinate (b) at (3.45,0);
\coordinate (c) at (1.725,0);\coordinate (d) at (1.725,.62);
\draw[edge] (a) to[out=43,in=137] (b) to[out=-137,in=-43] (a);
\draw[edA] (a)--(c)--(b)--(d)--(a) (c)--(d);
\node[dot,label=left:$a$] at (a) {};\node[dot,label=right:$b$] at (b) {};
\node[dot,label=below:$c$] at (c) {};\node[dot,label=above:$d$] at (d) {};
\node[text=ink] at (1.725,-1.7) {I \quad $4$ triangles};
\end{scope}
\begin{scope}[xshift=5.2cm]
\coordinate (a) at (0,0);\coordinate (b) at (3.45,0);\coordinate (c) at (1.725,0);
\draw[edge] (a) to[out=43,in=137] (b) to[out=-137,in=-43] (a);
\draw[edA] (a)--node[above]{I}(c)--node[above]{I}(b);
\node[dot,label=left:$a$] at (a) {};\node[dot,label=right:$b$] at (b) {};
\node[dot,label=below:$c$] at (c) {};
\node[text=ink] at (1.725,-1.7) {II \quad $10$ triangles};
\end{scope}
\begin{scope}[xshift=10.4cm]
\coordinate (a) at (0,-.95);\coordinate (b) at (3.45,-.95);
\coordinate (c) at (1.725,1.38);\coordinate (d) at (1.725,-.18);
\draw[edge] (a)--(d)--(b) (d)--(c);
\draw[edA] (a)--node[below]{I}(b);
\draw[edB] (a)--node[above left]{II}(c)--node[above right]{II}(b);
\node[dot,label=left:$o$] at (a) {};\node[dot,label=right:$p$] at (b) {};
\node[dot,label=above:$s$] at (c) {};\node[dot,label=left:$t$] at (d) {};
\node[text=ink] at (1.725,-1.7) {Tetrahedral sphere};
\end{scope}
\end{tikzpicture}
\caption{Building the dual of $D_{\rm sph}^{+}$. Replace each marked edge by the indicated digon. The exterior face of the tetrahedron is its fourth triangle.}\label{fig:digon}
\end{figure}

\begin{samepage}
\begin{theorem}[Finite separation certificate]\label{thm:nine}
For every $n$ and every binary factor,
$$W_f(D_{\rm sph}^{+})=N^6 I(A)$$
For fixed $1\le n\le9$, this gives the criterion
$$Z_f(D_{\rm sph}^{+})=Z_{f'}(D_{\rm sph}^{+})\quad\Longleftrightarrow\quad A\sim A'\quad\Longleftrightarrow\quad Z_f^{(0)}=Z_{f'}^{(0)}$$
for equality of all spherical contractions. In dimension $9$ the $14$-vertex test $D_{\rm sph}$ alone gives $324$ distinct values on the $349$ classes.
\end{theorem}
\end{samepage}

\begin{proof}
At fixed endpoint potentials $a,b$ the first insertion gives $Nq(a+b)$. The $2$ triangles coned at $c$ in the second construction have opposite boundary orders and the same alternating evaluation, so their exponents cancel. Summing the inserted weights over $c$ gives
$$N^2\sum_{c\in V} q(a+c)q(b+c)=N^2 u(a+b)$$
Assign $0,x,y,z$ to $o,p,s,t$, respectively. The original tetrahedral weight summed over $z$ is $N\mathbf 1_{y\in R_x}$. Multiplication by $Nq(x)$, $N^2 u(y)$ and $N^2 u(x+y)$ proves the identity. As a normalization check, $A=0$ gives $I(A)=N^9$.

Hora and Pudl\'ak~\cite{HoraPudlak9} give $31$ nonzero degenerate and $317$ nondegenerate classes in dimension $9$. Counting the zero form gives
$$1+31+317=349$$
The list in \texttt{planar9.py} contains the $32$ extensions from dimension $8$, including the empty support, and representatives obtained by changes of basis from the nondegenerate forms in the classification. For each of the $349$ supports we use the following calculation, with ordered pairs.
\begin{samepage}
\begin{verbatim}
for each support:
    for x in V:
        M = matrix of the contraction at x
        R[x] = kernel of M over the binary field
        q[x] = size of R[x]
    for x in V:
        u[x] = sum(q[y]*q[x+y] for y in V)
    record sum(q[x]*u[y]*u[x+y] for x in V for y in R[x])
\end{verbatim}
\end{samepage}
The $349$ integers $I(A)$ are distinct. Over the list we obtain
$$\min I=57283594551296,\qquad \max I=2^{81},\qquad \sum I=2425306826904214637232128$$
For example, the support \texttt{123 156 234 246 345 367} gives $J=2176000$ in dimension $8$ and $I=86854271768723456$ in dimension $9$. The script computes $u=N^{-1}H((Hq)^2)$ by character orthogonality, with $H$ the unnormalized Walsh transform and the square taken pointwise. For the smaller graph the same insertion rule gives
$$N^{-3}W_f(D_{\rm sph})=\sum_{x\in V}q(x)u(x)$$
This takes just $324$ distinct values.

As $I$ is invariant under linear substitutions, the distinct integers certify that the list exhausts the classes. Under extension by $k$ radical dimensions, $q$ is multiplied by $2^k$, $u$ by $2^{3k}$, and each admissible pair has $2^{2k}$ lifts. Thus $I$ is multiplied by $2^{9k}$. Extension reflects equivalence as in Theorem~\ref{thm:single}. Finally apply Theorems~\ref{thm:flow} and~\ref{thm:planar}.
\end{proof}

One can check completeness without a list of representatives from the classification. For $G=\mathrm{GL}_n(\mathbb F_2)$ let $d(g)$ be the dimension of the space of alternating trilinear forms fixed by $g$. Grouping the terms of Burnside's formula by conjugacy classes gives the number of orbits
$$c_n=\sum_{[g]}\frac{2^{d(g)}}{\#C_G(g)},\qquad (c_3,\ldots,c_9)=(2,2,3,6,12,32,349)$$
Here $d(g)$ is the nullity of $\bigwedge^3g-1$, since transposition preserves rank. To compute the weights, write $g$ in rational canonical form. For each irreducible $p$ let $\lambda$ be the partition of block lengths for $p$, with conjugate $\lambda'$ and multiplicities $m_j$. With $Q=2^{\deg p}$ the contribution to $\#C_G(g)$ is
$$Q^{\sum_i(\lambda'_i)^2}\prod_{j\ge1}\prod_{k=1}^{m_j}(1-Q^{-k})$$
Indeed, a homomorphism between blocks of lengths $a,b$ has $Q^{\min(a,b)}$ choices. Multiplying over ordered pairs gives the first factor. Modulo $p$ the induced matrix is block triangular when the lengths are ordered. It is invertible precisely when each diagonal block is invertible, giving the product of proportions above. Invertibility lifts since a power of $p$ kills the primary component. Different primary components contribute independently.

The program \texttt{burnside.py} runs through these canonical forms and checks that the weights $1/\#C_G(g)$ sum to $1$. The program \texttt{gpu9.py} evaluates $I$ by direct pair enumeration and \texttt{check.py} compares the results.

\section{Reconstruction in unbounded dimension}\label{sp:section}

We give $2$ ways to pass the small-dimensional barrier. The first allows arbitrary multiplicities of low-dimensional summands. The second uses individually identifiable vectors. Both concern the alternating associator. Quadratic refinements are invisible throughout this section.

\medskip
\noindent\textit{One graph for arbitrary sums of small forms.} Write $K_A=\{x:A(x,V,V)=0\}$ and call the form on $V/K_A$ the reduced form. We use direct sums with no mixed terms. Call a nonzero reduced form indecomposable if it cannot be written as a sum of $2$ positive-dimensional forms. Put
$$J_+(A)=N^{-15}W_f(D_{\rm sph}^{+})=N^{-9}I(A)$$
This is a positive dyadic rational. By Corollary~\ref{cor:additive} it is multiplicative under direct sums, and removing radical directions preserves it.

\begin{samepage}
\begin{theorem}\label{sp:sums}
Fix the ambient dimension $n$ without any upper bound. Suppose both reduced forms split as sums of forms of dimensions at most $9$. Then
$$Z_f(D_{\rm sph}^{+})=Z_{f'}(D_{\rm sph}^{+})\quad\Longleftrightarrow\quad J_+(A)=J_+(A')\quad\Longleftrightarrow\quad A\sim A'$$
More precisely, if the reduced form of $A$ has indecomposable summands $A_s$ with multiplicities $d_s$, the factorization
$$J_+(A)=\prod_s J_+(A_s)^{d_s},\qquad \dim K_A=n-\sum_s d_s\dim A_s$$
recovers every multiplicity and hence the radical dimension. Here $\dim A_s$ is the dimension of the space carrying $A_s$.
\end{theorem}
\end{samepage}

\begin{proof}
Adjoining radical directions to reach dimension $9$ identifies the list of all reduced forms of dimensions at most $9$ with the list in Theorem~\ref{thm:nine}. For each support $s$ in that certificate put $m_s=I(A_s)$ in dimension $9$, so $J_+(A_s)=2^{-81}m_s$. Compute the reduced dimension by taking the binary rank of the list of $9$ matrices $A_s(e_i,-,-)$ flattened to vectors. This is the rank of $x\to A_s(x,-,-)$. The finite counts are
$$
\begin{array}{|c|rrrrrrr|}\hline
\text{Reduced dimension}&0&3&5&6&7&8&9\\ \hline
\text{All classes}&1&1&1&3&6&20&317\\
\text{Decomposable positive classes}&0&0&0&1&0&1&3 \\ \hline
\end{array}
$$
Indeed, since the smallest positive dimension is $3$ and dimension $4$ is absent, every decomposable class in this range has a $3$-dimensional summand. Its complement has dimension $3$, $5$ or $6$. The $5$ products of the corresponding normalized values are distinct by cancellation of the same positive factor and Theorem~\ref{thm:nine}. This proves the second row without assuming uniqueness of decompositions.

Remove the zero class and those $5$ products. The remaining $343$ values are multiplicatively independent over the integers. Here are the details of the integer certificate. Replace each remaining $m_s$ by its odd part $b_s$. In one round form $P=\prod_s b_s$ over the current list. For each $s$, start with $a=b_s$, $c=P/b_s$. While $\gcd(a,c)>1$, divide $a$ by this gcd, keeping $c$ fixed. Mark $s$ precisely if the final $a$ exceeds one. Delete all marked indices simultaneously. Running this rule on the integers in \texttt{planar9.txt} gives
$$
\begin{array}{|c|rrr|}\hline
\text{Round}&\text{Input}&\text{Marked}&\text{Remaining}\\ \hline
1&343&335&8\\
2&8&8&0 \\ \hline
\end{array}
$$
The accompanying \texttt{sphere\_sums.py} implements the rank, product and gcd steps. In particular the only numerical input beyond the supports is the list already verified in Theorem~\ref{thm:nine}.

Every marked index has an odd prime divisor absent from the other current entries. Its valuation in a multiplicative relation among the normalized values forces the corresponding exponent to vanish. Applying the same argument in the second round proves independence. For explicit recovery, let $J$ be the product remaining at the start of a round. For each marked index $s$ choose such a prime $p_s$. Then
$$d_s=\frac{v_{p_s}(J)}{v_{p_s}(J_+(A_s))}$$
and we remove all recovered powers before the next round.

Any decomposition into small summands can be refined until all positive summands are indecomposable. Independence forces their multiplicities to agree for equal values of $J_+$. Matching the summands and adjoining the remaining radical dimensions gives a linear equivalence. The converse follows from the face formula.
\end{proof}

\medskip
\noindent\textit{Recovering a subspace from rooted insertions.} We now allow large indecomposable forms. A digon with boundary vertices labeled $a,b$ gives an edge weight by summing its interior potentials, including the triangle signs. We work with weights depending only on $x=a+b$. Rational linear combinations are allowed since any decorated closed evaluation then expands as a finite linear combination of ordinary spherical evaluations. The following rules are sufficient. The empty decoration gives $1$, the first insertion gives $Nq(x)$, and consecutive insertions multiply the weights. Coning a digon at $c$ and decorating $ac,bc$ gives convolution
$$(F*G)(a+b)=\sum_{c\in V}F(a+c)G(b+c)$$
because the $2$ undecorated triangle signs cancel. Thus every expression in $1,q$, pointwise multiplication, convolution and rational linear combinations is available.

It suffices first to treat reduced forms. For general forms, the radical size is the multiplicity of rank zero in Theorem~\ref{thm:prism}. Once this size is known, all spherical evaluations on the reduced form follow by dividing out the zero summand in Corollary~\ref{cor:additive}. The zero form itself is already detected by Remark~\ref{rem:tetrahedron}.

\begin{samepage}
\begin{theorem}\label{sp:pin}
Let $A$ be nonzero and reduced in any dimension. Take a finite list $c(x)$ of edge expressions as the color of $x$. Form the span
$$H=\left\langle x\in V:\#c^{-1}(c(x))=1\right\rangle$$
of the vectors whose color occurs once. For any form $A'$ of the same dimension,
$$\operatorname{codim} H\le2,\qquad Z_f^{(0)}=Z_{f'}^{(0)}\quad\Longrightarrow\quad A\sim A'$$
with the codimension condition imposed on the first input alone. For fixed colors and dimension a finite list of spherical contractions suffices.
\end{theorem}
\end{samepage}

\begin{proof}
For any available edge function $F$ we can recover $\sum_xF(x)$. Indeed the doubled triangle with one vertex zero and the other $2$ free gives $N\sum_xF(x)$ when a single edge incident with zero is decorated. The joint histogram of the coordinates of $c$ therefore agrees on the $2$ inputs. To see this explicitly, choose the finite set of possible values of each coordinate over all forms of this dimension. Univariate Lagrange interpolation and pointwise products give the indicators of each joint color. Summing gives their multiplicities. This also shows finiteness even if the set of possible values is obtained by exhaustive enumeration.

Every singleton color thus provides a matched pair of point masses. The identities
$$\delta_a*\delta_b=\delta_{a+b},\qquad \sum_x\delta_a(x)\delta_b(x)=\delta_{ab}$$
give all sums of these vectors and detect the relations among the sums. Consequently the $2$ spans are identified by a linear map, and every $h\in H$ has a matched point mass. We use this identification from now on. On a tetrahedral sphere pin the potentials opposite the zero vertex to $h_1,h_2,h_3$ by these $3$ edge weights. The evaluation is $(-1)^{A(h_1,h_2,h_3)}$, identifying the restrictions to $H$.

Suppose the codimension is $2$. On a tetrahedral sphere with potentials $0,x,y,h$ pin $h\in H$ and require that $x,y,x+y$ lie outside $H$ by decorating their $3$ difference edges with $1-\sum_{a\in H}\delta_a$. This selects exactly the ordered lifts of quotient bases. The tetrahedral sign is $(-1)^{A(x,y,h)}$. On the edge from zero to $x$ we may in addition perform the $4$-triangle insertion of Proposition~\ref{prop:joint} and pin its $2$ internal vertices to arbitrary $a,b\in H$. Both have an edge to the zero endpoint by construction. Its contribution is $(-1)^{A(x,a,b)}$. The analogous insertion is possible for $y$. Repeating these insertions gives every binary character sum of the following joint data on the selected ordered pairs.
$$\big(A(x,-,-)|_{H^2},\ A(y,-,-)|_{H^2},\ A(x,y,-)|_H\big)$$
Indeed, for the last component it suffices to vary the single potential $h$ by linearity. For the first $2$ components one uses a separate insertion for each required pair of basis vectors. Character orthogonality recovers the full joint distribution. Choose any pair on the first side and a matching pair on the second. Together with the identified basis of $H$ they give bases on which all trilinear coefficients agree. Alternation accounts for every coefficient with repeated arguments.

For codimension one use the doubled triangle with free $x$ outside $H$ and the same pinned $4$-triangle insertions on the edge $0x$. The unused potential contributes a factor of $N$. This recovers the distribution of $A(x,-,-)|_{H^2}$, sufficient to extend the matched basis by one vector. Codimension zero was settled by the pinned tetrahedron alone. Only finite interpolations and character sums were used.
\end{proof}

\begin{samepage}
\begin{remark}\label{sp:stable}
There is a canonical strongest partition for these rules. Start with the partition by $q$, and refine each class by the counts
$$(\mathbf 1_C * \mathbf 1_D)(x)=\#\{y\in C:x+y\in D\}$$
for pairs of current classes. This terminates after at most $N-1$ strict refinements. At termination the functions constant on classes form an algebra for both products. Inductively each class indicator was obtained by interpolation, so the algebra is exactly the one generated by the rules. For a comparison one runs the refinement simultaneously on both spaces with convolution performed separately in each. A discrepancy of class sizes already supplies a separating spherical combination.
\end{remark}
\end{samepage}

Even the color $(q,q*q)$ gives examples beyond the dimension bound of Theorem~\ref{thm:nine}.

For the $4$ supports in \texttt{sphere\_sums.py} we obtain the following counts.
$$
\begin{array}{|c|rrr|}\hline
n&\#\text{ colors}&\#\text{ singleton colors}&\dim H\\ \hline
 10&182&49&10\\
 11&472&141&11\\
 12&1194&260&10\\
13&3242&1549&13\\ \hline
\end{array}
$$
For example the $12$-dimensional input has support
\begin{center}
\texttt{78c 12b 49c 67a 256 26b 26a 159 278 15b 457 8ac 23b 389 89a}
\end{center}
where $\mathtt{a},\mathtt{b},\mathtt{c}$ stand for $10,11,12$. The last $2$ basis directions in this case are provided by the joint character sums in the proof.

\medskip
\noindent\textit{$3$ missing directions.} We keep the notation of Theorem~\ref{sp:pin}. Suppose $H$ has codimension $3$. Let $Q=V/H$, let $\omega$ be the pullback of the unique nonzero alternating volume on $Q$, and put
$$R=\{r\in H:A(r,H,H)=0\}$$
The radical $R$ refers to the restriction. It can be nonzero even when $A$ is reduced.

\begin{samepage}
\begin{theorem}\label{sp:three}
Let $A$ be reduced and $\dim(V/H)=3$. Set $L_x=A(x,-,-)|_{H^2}$ and $L(W)=\{L_x:x\in W\}$. For another form of the same dimension we have
$$Z_f^{(0)}=Z_{f'}^{(0)}\quad\Longrightarrow\quad A\sim A'$$
provided at least one of the following conditions holds.
\begin{itemize}
\item There is no $g\in\mathrm{GL}(V)$ fixing $H$ pointwise with $g^*A=A+\omega$.
\item $A(R,H,V)=0$.
\item $\dim(L(V)/L(H))\le 2$.
\end{itemize}
In particular the conclusion holds when the restriction to $H$ is reduced. The conditions concern only the first input. For a fixed list of colors and dimension, finitely many diagrams suffice.
\end{theorem}
\end{samepage}

\begin{proof}
Prism inversion first shows that both forms are reduced. As before, we identify $H$ and the restriction to $H$ on both sides. Write
$$L_x=A(x,-,-)|_{H^2},\qquad B_{xy}=A(x,y,-)|_H$$
The pair calculation of Theorem~\ref{sp:pin} still gives the joint histogram of $(L_x,L_y,B_{xy})$ for lifts of ordered independent pairs in $Q$. The $3$ exclusions $x,y,x+y\notin H$ characterize these pairs in any quotient dimension.

Call $(x,y,z)$ a frame if it lifts an ordered basis of $Q$. We claim that the spherical data give, for each fixed value of
$$(L_x,L_y,L_z,B_{xy},B_{yz},B_{zx})$$
the sum of $(-1)^{A(x,y,z)}$ over all frames with this value. Use a tetrahedron with potentials $0,x,y,z$ and require all $6$ edge differences to lie outside $H$. The $4$-triangle insertions on $0x,0y,0z$ supply all characters of the first $3$ entries. To test $B_{xy}$ at $h\in H$, subdivide the face $0xy$ by a new vertex pinned to $h$ on its edge to zero. The old face had sign one, and the new faces give the product $(-1)^{A(h,x,y)}$. Do this independently in the $3$ faces through zero, inserting the edge decorations in digons along the original sides. The fourth face supplies precisely the sign $(-1)^{A(x,y,z)}$. Character inversion therefore gives the signed histogram under the $6$ exclusions.

The only extra triples counted have $z=x+y+h$ for a unique $h\in H$. For each such $h$ the pair histogram determines their full contribution. Indeed $L_z=L_x+L_y+L_h$, with
$$B_{yz}=B_{xy}+L_y(h,-),\qquad B_{zx}=B_{xy}+L_x(h,-),\qquad A(x,y,z)=B_{xy}(h)$$
by trilinearity and alternation. Subtracting proves the claim.

$2$ frames on the first side with identical entries and opposite signs yield a linear map taking the first to the second and fixing $H$ pointwise. The difference $g^*A+A$ vanishes on triples meeting $H$ and takes value one on the first frame, so equals $\omega$. Conversely such a $g$ permutes each bin of frames, reversing signs. Hence complete cancellation occurs precisely when such a $g$ exists. Under the first hypothesis a nonzero signed sum gives a pair of frames, one on each side, with matching entries and sign. These frames extend the identified basis of $H$ to bases with all coefficients equal.

For the second hypothesis choose a common complement $M$ of $L(H)$ in $\Lambda^2 H^*$, where $L$ denotes the map $x\to L_x$. Put $U=L^{-1}(M)$. Then $U+H=V$ and $U\cap H=R$. If $R=0$, any $g$ as in the first condition would preserve $U$ since $L_{gx}=L_x$. Its action on $U$ preserves every alternating $3$-form there, whereas $\omega|_U\ne0$. This proves the assertion for $R=0$.

Suppose now $R\ne0$. The pair histogram detects $A(R,H,V)=0$ since it records $L_x$ for every $x$ outside $H$, and we know the restriction on $H$. Thus the condition holds also on the second side. With representatives in $U$ we obtain linear maps
$$\ell:Q\to M,\qquad B:\Lambda^2 Q\to H^*, \qquad \ell(\bar x)=L_x,\quad B(\bar x\wedge\bar y)=B_{xy}$$
Changes of representatives by $R$ leave both values fixed. Restrict the pair histogram to $L_x,L_y\in M$ and divide the counts by $(\#R)^2$. This gives the distribution of $(\ell(u),\ell(v),B(u\wedge v))$ on ordered independent $u,v\in Q$.

We verify that this distribution determines the $2$ maps up to a common change of basis in $Q$. The image of $\ell$ is read off by adjoining zero to the first coordinates. Write $b_{ij}=B(e_i\wedge e_j)$ for an ordered basis.

In rank $3$ the labels $\ell(u)$ identify the vectors, giving all pair values.

In rank $2$ fix a basis $\ell(e_1),\ell(e_2)$ of the image and let $e_3$ be the unique nonzero vector in the kernel. Pairs with second label zero determine $b_{13},b_{23}$. For the chosen labels the possible values of $b_{12}$ are
$$B((e_1+s e_3)\wedge(e_2+t e_3))=b_{12}+t b_{13}+s b_{23}$$
Thus the distribution gives exactly the coset $b_{12}+\langle b_{13},b_{23}\rangle$.

In rank one choose $e_2,e_3$ a basis of the kernel $K$. Their value $b=b_{23}$ is independent of the basis and given by pairs with both labels zero. The map
$$K\to H^*/\langle b\rangle,\qquad k\to B(e_1\wedge k)+\langle b\rangle$$
is independent of the choice of $e_1$ outside $K$. Its image is given by the pairs with first label nonzero and second label zero, after adjoining zero and passing to the quotient. $2$ linear maps with the same image are matched by a change of basis of their equal-dimensional domains, by lifting a basis of the image and completing in the kernel. This aligns the $2$ maps on $K$ modulo $\langle b\rangle$. Adding $s e_2+t e_3$ to $e_1$ changes $b_{12},b_{13}$ by $t b,s b$, removing both remaining discrepancies.

In rank zero the distribution gives the image of $B$ after adjoining zero. Indeed $\Lambda^2 Q$ identifies with $Q^*$ by the volume, and every nonzero covector corresponds to the wedge of a basis of its kernel. Under this identification the exterior-square action is the full contragredient action since all determinants are one. Hence any domain change matching the $2$ maps $B$ is induced by a basis change in $Q$.

Choose matching quotient bases and lift them into $U$. Only the sign on the resulting frame can still differ. For $0\ne r\in R$ some pair of these lifts satisfies $B_{xy}(r)=1$, after renaming the lifts. Otherwise $A(r,V,V)=0$ by the second hypothesis, contrary to reduction. For the remaining lift $z$ we have
$$A(x,y,z+r)=A(x,y,z)+B_{xy}(r)=A(x,y,z)+1$$
so adding $r$ reverses the sign and preserves all $6$ entries. We have thus matched all coefficients under the second hypothesis.

We finish with the third hypothesis. The normalized labels $\ell(\bar x)=L_x$ for $x\in U$ are still well defined, since their ambiguity is $R$. Their rank is the dimension in the hypothesis and it is read from the pair histogram. For a normalized label $a$ write
$$D_a=\{a(r,-):r\in R\}\subset H^*$$
Adding $r\in R$ to $y$ changes $B_{xy}$ by $L_x(r,-)$. In particular $D_0=0$. Rank zero already satisfies the second hypothesis. We may assume the first hypothesis fails. Thus it suffices to match the $6$ entries of some frame, since the sign on the first side can then be reversed within its bin.

In rank one let $a$ be the nonzero label and take normalized lifts $x,y,z$ of a basis with labels $a,0,0$. As before $b=B_{yz}$ is independent of the kernel basis. On $K=\ker\ell$ the map
$$\bar y\to B_{xy}\quad\text{modulo }D_a+\langle b\rangle$$
is linear and independent of both lifts and of the choice of $\bar x$ outside $K$. Indeed changing $y$ by $R$ contributes $D_a$, changing $x$ by $R$ contributes zero, and changing $\bar x$ by $K$ contributes a multiple of $b$. The pair histogram gives its image as before. Match the $2$ maps by choosing kernel bases. Adding $y,z$ to $x$ adjusts the $2$ multiples of $b$ independently. Adding elements of $R$ independently to $y,z$ then adjusts the $2$ errors in $D_a$, leaving $B_{yz}$ fixed.

In rank $2$ fix a basis $a,b$ of the image and choose normalized lifts $x,y,z$ with labels $a,b,0$, all outside $H$. These automatically form a frame. We need the joint distribution of $B_{xz},B_{yz}$ with $z$ shared. Take the $2$ tetrahedra $0,x,z,h$ and $0,y,z,k$ from the pair calculation. Slit each along the edge $0z$ and glue their $2$ boundary digons to one another, identifying the $2$ zero vertices and the $2$ vertices labeled $z$. This is a sphere. The $2$ exponents add, so independent choices of $h,k\in H$ give all characters of the joint distribution. The exterior exclusions and the $3$ labels are imposed by edge decorations as before. Thus we can first choose frames on both sides with identical $B_{xz},B_{yz}$.

For each such fixed $z$ all other choices of $x,y$ with labels $a,b$ are obtained by adding multiples of $z$ and elements of $R$, since $\bar z$ generates the kernel. These changes preserve the $2$ matched entries because $L_z=0$. The possible values of $B_{xy}$ form exactly the coset
$$B_{xy}+D_a+D_b+\langle B_{xz},B_{yz}\rangle$$
All cross terms vanish by $L_z=0$ and $R\subset\ker L$. This coset is the full support of the ordinary pair distribution at labels $a,b$, which does not refer to $z$. It is therefore the same on both sides. Matching $B_{xy}$ completes the proof. All the constructions involve only finitely many insertions and character sums.
\end{proof}

\medskip
\noindent\textit{Characters of the lift ambiguity.} In the remaining rank $3$ case the quotient vectors themselves are distinguished. The issue is that the $2$ occurrences of one lift in a cyclic list of pairs cannot be identified for free in a spherical calculation. The following criterion deals with this difficulty.

\begin{samepage}
\begin{theorem}\label{sp:tworad}
In Theorem~\ref{sp:three} one can replace the $3$ alternatives by the single sufficient condition $\dim R\le2$. More generally assume that $\dim(L(V)/L(H))=3$. Identify $Q$ with the normalized labels in $M$, writing $a_u$ for the label of $u\in Q$. For each linear $h:Q\to H$ put
$$T_h(u,v)(r)=a_u(h(v),r),\qquad r\in R$$
It suffices that the space of $h$ for which $T_h$ is symmetric be spanned by those symmetric cases admitting independent $y,z$ with $T_h(y,z)=0$.
\end{theorem}
\end{samepage}

\begin{proof} Lower label ranks are covered by Theorem~\ref{sp:three}. Assume rank $3$ and complete cancellation. On each side choose a linear section $u\to x_u$ into $U$. The choice is unique up to a map $f:Q\to R$. For $B(u,v)=A(x_u,x_v,-)|_H$, changing sections adds
$$(\partial f)(u,v)=a_u(f(v),-)+a_v(f(u),-)$$
Indeed $A(R,R,H)=0$. All data defining $\partial$ are common. We must match $B$ modulo the image of this linear map, since a sign reversal then matches the remaining volume coefficient.

The binary volume identifies $\Lambda^2Q$ with $Q^*$. Thus every functional on the space of $B$ has the form
$$\langle h,B\rangle=B(y,z)(h(x))+B(z,x)(h(y))+B(x,y)(h(z))$$
in any ordered basis $x,y,z$ of $Q$. This is the trace pairing under the volume identification. Varying $f(x),f(y),f(z)$ independently shows that the functional vanishes on every $\partial f$ precisely when $T_h$ is symmetric.

Suppose $T_h(y,z)=0$ for an independent pair and complete it to the indicated basis. Use $3$ tetrahedra for the successive pairs $(x,y),(y,z),(z,x)$, with the fourth potentials pinned respectively to $h(z),h(x),h(y)$. As in the preceding proof, slit and glue the first $2$ along the spoke to $y$ and the last $2$ along the spoke to $z$. This gives a sphere. Impose the normalized labels on the $4$ spokes by the $4$-triangle tests. There are $4$ independent lift choices, one for each of $x,y,z,x$ in that order. The inner $2$ ambiguities cancel by symmetry. The $2$ endpoint contributions vanish separately by $T_h(y,z)=T_h(z,y)=0$. For the resulting sum $S_h$ over the $4$ independent shifts we obtain
$$S_h=(\#R)^4(-1)^{\langle h,B\rangle},\qquad \frac{S_h}{S_0}=(-1)^{\langle h,B\rangle}$$
so normalization recovers the required character. This explains the condition on the endpoints. Symmetry alone would only cancel their contributions for equal shifts.

The recovered characters determine the coset of $B$ if their indices span the annihilator. If $\dim R\le2$ every symmetric $T_h$ admits the required pair. Indeed if $T_h(y,y)\ne0$ for some $y$, a nonzero vector in the kernel of $T_h(y,-):Q\to R^*$ is independent of $y$. Otherwise $T_h$ factors through $\Lambda^2Q$, whose dimension is $3$. Its kernel there contains a nonzero bivector, necessarily decomposable. This proves both assertions.
\end{proof}

There is a second criterion even for a large radical. Still in rank $3$, suppose there is an independent pair $p,q$ in $Q$ with lifts $v,w$ satisfying $A(v,w,R)=0$. This suffices for reconstruction. Here the lifts need not be normalized, provided their labels are imposed consistently.

\begin{proof} Complete cancellation is again the only case to consider. Choose $x$ outside the span of $p,q$, and take lifts $X,Y=X+v,Z=X+w$ of the basis $x,x+p,x+q$. Use a triangular bipyramid with poles $0,t$ and rim $X,Y,Z$. Fix the $3$ rim labels by tests on the spokes from zero, and require $L_{t+X}=L_X$ on the remaining pole's spoke to $X$. Thus $t\in R$ since $\ker L=R$. With these same, possibly unnormalized, labels, the linear map $\partial$ is still known, using $L_X,L_Y,L_Z$ in the chosen basis. The first pole contributes zero exponent. For fixed $t$ the other exponent is
$$A(t,X+Y,Y+Z)$$
At the chosen lifts this is zero by hypothesis. Allowing arbitrary shifts of the rim vertices in $R$, the exponent is linear in the shifts since $A(R,R,R)=0$. Its sum of signs is therefore $\ge0$, and positive at $t=0$. So the total is nonzero on the first side and hence equal and nonzero on the second.

Subdivide the $3$ faces at pole zero by the $3$ pinned potentials for any $h$ annihilating the image of $\partial$. This multiplies each summand by the same character of $B$, because now each rim vertex is shared by both adjacent faces. Dividing by the initial sum reads the character. This recovers the entire coset and completes the argument.
\end{proof}

The finite program \texttt{lift\_characters.py} checks the endpoint condition and the $4$ independent lift sums in small binary spaces.

The program \texttt{pinned\_three.py} tests the distribution argument for maps into a binary plane.

\section{Matrix equivalence and scalar equivalence}\label{sec:gauge}

The central sign gives a convenient way to separate the $2$ products. Put
$$e_a^\pm=\frac12(d_{(0,a)}\pm d_{(1,a)})$$
for $a\in V$. Products of opposite sectors vanish. Within the plus sector the product is $e_a^+ e_b^+=e_{a+b}^+$, and in the minus sector it is $e_a^- e_b^-=(-1)^{f(a,b)}e_{a+b}^-$. We call these the even and odd algebras. The latter, denoted $A_f$, will have its own orthonormal basis $e_a=e_a^-$ and unit $e_0$. These signed products include the octonion model of Albuquerque and Majid~\cite{AM}. For related twisted group algebras described by cubic forms see Morier-Genoud and Ovsienko~\cite{MO}.

\begin{samepage}
\begin{lemma}\label{lem:gauge}
Suppose $P+P'$ is additive after a linear identification of grades. There are phases $c_a\in\mathbb T$ such that
$$Ue_a=c_a e'_a,\qquad U(e_a e_b)=(Ue_a)(Ue_b)$$
for all $a,b\in V$. This monomial unitary $A_f\to A_{f'}$ extends to an isomorphism of the full complex loop algebras.
\end{lemma}
\end{samepage}

\begin{proof}
Identify the grades first. The difference $F=f+f'$ is a normalized cocycle because the third polars agree. It is symmetric because the second polars agree. In the abelian group with underlying set $\mathbb T\times V$ and multiplication $(z,a)(w,b)=(zw(-1)^{F(a,b)},a+b)$, lift a basis of $V$. Multiply each lift by an element of the circle so that its square is one, using complex square roots. These commuting lifts extend to a section $a\to(c_a,a)$. Thus $c_ac_b(-1)^{F(a,b)}=c_{a+b}$, giving
$$(c_a e'_a)(c_b e'_b)=c_ac_b(-1)^{f'(a,b)}e'_{a+b}=(-1)^{f(a,b)}c_{a+b}e'_{a+b}$$
as required for multiplicativity. Since the coefficients have modulus one the map preserves the metric. Identify the $2$ copies of $\mathbb C[V]$ on the even sectors.
\end{proof}

\medskip
\noindent\textit{A matrix interpretation of the planar test.} Let $U$ be a unitary matrix over a nonzero unital complex $C^*$-algebra. Write $(U\boxtimes U)_{(i,j),(a,b)}=U_{ia}U_{jb}$, in that order. We say that $U$ carries $A_f$ to $A_{f'}$ if $m_{f'}(U\boxtimes U)=U m_f$ for their respective products.

\begin{samepage}
\begin{theorem}\label{thm:connector}
For a nonzero unital $C^*$-algebra $B$ write
$$\mathcal U_B(f,f')=\{U\in M_N(B): U^*U=UU^*=1,\quad m_{f'}(U\boxtimes U)=Um_f\}$$
for the unitary solutions. At fixed $1\le n\le9$ the following are equivalent.
\begin{enumerate}
\item $A\sim A'$ under a linear change of grades.
\item $\mathcal U_{M_N(\mathbb C)}(f,f')\ne\emptyset$.
\item $\mathcal U_B(f,f')\ne\emptyset$ for some $B$.
\item $Z_f^{(0)}=Z_{f'}^{(0)}$ on all spherical diagrams.
\item $Z_f(D_{\rm sph}^{+})=Z_{f'}(D_{\rm sph}^{+})$.
\end{enumerate}
Each implication from one item to the next holds in arbitrary dimension.
\end{theorem}
\end{samepage}

\begin{proof}
After relabeling, suppose $A=A'$. The difference $F=f+f'$ is a $2$-cocycle. On $\ell^2(V)$ take the signed permutation matrices
$$D_a\delta_b=(-1)^{F(a,b)}\delta_{a+b},\qquad D_aD_b=(-1)^{F(a,b)}D_{a+b}$$
where the second identity follows from the cocycle law. The diagonal matrix with blocks $D_a$ therefore carries the first product to the second. This proves the first implication and the next is immediate.

Any such unitary fixes the unit. Indeed multiplicativity with first argument $e_0$ says that left multiplication by $Ue_0$ in the target fixes every column of $U$. Multiplication on the right by $U^*$ gives the identity matrix, which applied to $e'_0$ yields $Ue_0=e'_0$. Here left multiplication means the matrix obtained by expanding the scalar target structure constants with the entries of $Ue_0$ as left coefficients. Unitarity then also gives $(e'_0)^*U=e_0^*$.

The cap $B_f=e_0^*m_f$ has matrix $\operatorname{diag}((-1)^{P(a)})$, so its adjoint cup is its inverse tensor. The cap, the cup and the cyclic vertex $B_f(m_f\otimes\mathrm{id})$ all intertwine the ordered tensor powers of $U$ with their primed counterparts. Indeed scalar intertwiners can be composed and tensored in order, and their adjoints intertwine because ordered tensor powers of a unitary are products of unitary leg matrices. A spherical diagram can be punctured in a face and sliced horizontally, placing each trivalent vertex with all inputs above it by bending its edges with cups and caps. The $2$ bend identities hold since the cap and cup matrices are inverses. The cyclic order is preserved, so closed evaluations agree.

For the odd algebra, the vertex sign is $(-1)^{\tau_f}$ on triples of sum zero, and an edge contributes $(-1)^{P(a)}$. Its evaluation is therefore $W_f(D)$. Theorem~\ref{thm:flow} transfers equality to the full algebra. The last forward step is immediate and Theorem~\ref{thm:nine} closes the cycle in the stated range.
\end{proof}

\medskip
\noindent\textit{The first handle and orthogonal sums.} Use the theta diagram $\Theta$ with identical cyclic orders on its $2$ vertices. It has one face and genus one. The grades are $a,b,a+b$. The $2$ vertex terms cancel and the edge terms give
$$W_f(\Theta)=\sum_{a,b\in V}(-1)^{B_P(a,b)}$$
On a $3$-dimensional volume block let $P_o$ be the indicator of the nonzero vectors and let $P_s$ be the indicator of a single nonzero vector. Both have the same third polar, since the coefficient of the product of all $3$ coordinates is the sum of the values modulo $2$, equal to one in each case. For $P_o$, the second polar is one precisely when $a,b$ are distinct and nonzero, giving $7\cdot6=42$ pairs. For $P_s$, let $v$ be the marked vector. Exactly one of $a,b,a+b$ must equal $v$, since all $3$ cannot equal $v$. Each choice of its position leaves $6$ choices for a second entry, excluding $0$ and $v$. Using Theorem~\ref{thm:flow} with cycle rank $2$, we obtain
$$\begin{array}{|c|cc|}\hline
 & W_f(\Theta)& Z_f(\Theta)\\ \hline
 P_o&64-2\cdot42=-20&2(64-20)=88\\
 P_s&64-2\cdot18=28&2(64+28)=184\\ \hline
\end{array}$$
so one torus diagram distinguishes the algebras. No collection of spherical tests separates these $2$ complex algebras. Theorem~\ref{thm:connector} explains their matrix equivalence.

\begin{samepage}
\begin{proposition}\label{prop:blocks}
Fix $n$. Suppose that, up to linear terms and a linear change of variables, the square maps have the form
$$P=P_o^{\oplus a}\oplus P_s^{\oplus b'}\oplus Q,\qquad n=3a+3b'+s$$
with $Q$ quadratic on an $s$-space and no cross terms. Within this family
$$Z_f(\Theta)=Z_{f'}(\Theta)\quad\Longleftrightarrow\quad \mathbb C[L_f]\simeq\mathbb C[L_{f'}]$$
as complex algebras.
\end{proposition}
\end{samepage}

\begin{proof}
If the quadratic polar has rank $r$, the sum factors as
$$W_f(\Theta)=(-20)^a 28^{b'} 2^{2s-r}$$
The quadratic contribution follows by summing one character at a time. The valuations at $5$ and $7$ recover $a,b'$, then the dimension gives $s$ and the power of $2$ gives $r$. Alternating bilinear forms of the same rank are equivalent by splitting off symplectic planes. Their quadratic refinements differ by a linear form after this change. The singleton points can likewise be matched by linear substitutions. Apply Lemma~\ref{lem:gauge}. Conversely every abstract algebra isomorphism preserves the intrinsic contractions.
\end{proof}

The splitting assumption matters. On $4$ coordinates $x_1x_2x_3+x_1x_4$ and $x_1x_4$ both give $W_f(\Theta)=64$, since summing over the fourth coordinate of each argument forces both first coordinates to vanish. Adjoin a disjoint term $x_5x_6x_7$ to both. The theta values remain equal, yet the resulting $2$ nonassociative algebras have different nucleus dimensions. Indeed the radical dimensions of their third polars are one and $4$. The odd nucleus is spanned precisely by its radical grades. For fixed homogeneous second and third inputs the associators from distinct first grades have distinct output grades, so cancellation cannot enlarge it. The even algebra contributes its entire dimension. Thus the full nuclei have dimensions $128+2$ and $128+16$, respectively.

\medskip
\noindent\textit{The coefficient algebra when singleton colors span.} The pinned-subspace criterion has an operator counterpart. Suppose the associator is reduced and $H=V$ in Theorem~\ref{sp:pin}. For $2$ factors with linearly equivalent associators, identify their grades using an equivalence and write $F=f'+f$, a binary $2$-cocycle. This identification is unique. Indeed any linear automorphism preserves $q$ and all its edge expressions, hence fixes the singleton colors and their span pointwise.

\begin{samepage}
\begin{proposition}\label{sp:diag}
Under these assumptions every unitary matrix carrying the odd product of $f$ to that of $f'$ is diagonal after the identification. Its universal coefficient algebra is the twisted group algebra with basis $D_a$ and multiplication
$$D_aD_b=(-1)^{F(a,b)}D_{a+b}$$
In particular the unitary quantum automorphism group of either product is the classical group $\widehat V$. The least matrix size for the pair is $2^{r/2}$, where $r$ is the binary rank of the alternating form $F(a,b)+F(b,a)$.
\end{proposition}
\end{samepage}

\begin{proof}
For either graded product $m$ put $m_L=m(m\otimes\mathrm{id})$, $m_R=m(\mathrm{id}\otimes m)$. Each basis vector is an eigenvector since
$$m_Lm_R^*e_a=\left(\sum_{b,c}(-1)^{A(b,c,a+b+c)}\right)e_a=Nq(a)e_a$$
by character orthogonality. For diagonal operators $D(\varphi)$ and $D(\psi)$ with the indicated functions on their diagonals,
$$m\big(D(\varphi)\otimes D(\psi)\big)m^* =D(\varphi*\psi)$$
because the $2$ signs cancel. Thus composition, linear combination and the displayed operations construct all the edge expressions as intertwiners, by unitarity and the ordered tensor rule. In particular each matched point mass intertwines. These rank-one projections force diagonality.

On the diagonal the product relation is exactly the displayed twisted law. Its left regular realization consists of unitaries and is linearly independent by evaluation at $\delta_0$. Every word in arbitrary unitary solutions reduces to a linear combination of the generators since $D_0=1$ and $D_a^*=(-1)^{F(a,a)}D_a$. This proves universality. For equal factors the resulting ordinary group algebra has spectrum $\widehat V$, with coproduct $D_a\to D_a\otimes D_a$.

In general the basis elements indexed by the commutator radical span the center by conjugation with the $D_a$. Taking coset representatives makes the algebra free of rank $2^r$ over its center. Each simple summand therefore has vector-space dimension $2^r$, hence matrix size $2^{r/2}$.
\end{proof}

\section{Reconstruction from planar contractions}
\label{tn:section}

We now remove the dimension bound from the equivalence between spherical tests and operator-valued isomorphism. This assertion does not identify the orbit of the alternating $3$-form in high dimension. The construction alone gives no finite bound on the dimension of the coefficient algebra.

We use reconstruction from intertwiners in the sense of Woronowicz~\cite{WorT}. For unitary fiber functors and monoidal equivalence see Bichon, De Rijdt and Vaes~\cite{tnBDV}. Young~\cite{tnYoung} treats real orthogonal transformations of tensors. For families of complex tensors, Young~\cite[Theorem 9.0.1]{YoungThesis} characterizes quantum orthogonal equivalence by equality of planar contractions with adjoints allowed. The point here is that we can eliminate the adjoints. Bending a leg of the multiplication vertex produces its adjoint in the given cyclic order, so ordinary spherical graphs suffice. We also construct the faithful trace explicitly.

\medskip
\noindent\textit{Eliminating adjoints and units.} On the odd Hilbert space $H$ replace $e_a$ by the orthonormal basis $v_a=\mathrm i^{P(a)}e_a$, using the integer representatives $0,1$ of the bits. The cap $B_f$ in the proof of Theorem~\ref{thm:connector} is now the ordinary dot product and the cup is $\Omega=\sum_a v_a\otimes v_a$. Write
$$m(v_a,v_b)=g(a,b)v_{a+b},\qquad g(a,b)=(-1)^{f(a,b)}\mathrm i^{P(a)+P(b)-P(a+b)}$$
Here $g(a,a)=1$. The commutator identity gives $g(b,a)=\overline{g(a,b)}$. On $a+b+c=0$ the values $g(a,b),g(b,c),g(c,a)$ coincide by cyclicity of the vertex. Consequently
$$m^*=(\mathrm{id}\otimes m)(\Omega\otimes\mathrm{id}),\qquad v_0=N^{-1}m\Omega$$
Indeed the coefficient of $v_a\otimes v_b$ at input $v_c$ in the first right hand side is $g(a,c)$ when $a+b=c$ and zero otherwise. On this support $g(a,c)=g(b,a)=\overline{g(a,b)}$. Thus bending the wires implements the adjoint without introducing a crossing.

Let $\mathcal C(k,l)$ be the linear span of ordered diagrams $H^{\otimes k}\to H^{\otimes l}$ generated by $m,\Omega,\Omega^*$, identities and adjoints, with $H^{\otimes0}=\mathbb C$. In a second version we include the ordinary flip $F$ of $2$ factors as a generator. In either version use primes for the other algebra. By the cup identities, a closed expression without flips reduces to a linear combination of products of spherical trivalent contractions and circles. A circle contributes $N$. The odd trivalent evaluation is $W_f$ by change of basis from Section~\ref{sec:gauge}. If flips are allowed, regard them as crossings of independent wires and suppress them to obtain a ribbon diagram of possibly positive genus with the same slots at all vertices. These reductions include self-edges and disconnected networks. By Theorem~\ref{thm:flow}, equality of the spherical contractions gives equality of all closed evaluations without flips. Agreement in all genera gives the same conclusion with flips.

\medskip
\noindent\textit{Constructing the intertwining matrix.} We give the argument for any family of maps between tensor powers with the standard cup, its cap and all adjoints included. Assume that the $2$ families have the same dimensions and identical evaluations of all closed ordered expressions in these generators. Gluing a diagram to the adjoint of another gives a Gram matrix, much as in the reflection positivity criterion of Freedman, Lov\'asz and Schrijver~\cite{FLS} for graph homomorphism counts. In this construction the flip, if used, is a specified generator.

\begin{samepage}
\begin{lemma}\label{tn:gram}
Replacement of generators gives linear bijections
$$\theta_{kl}:\mathcal C(k,l)\to\mathcal C'(k,l),\qquad \|\theta_{kl}(T)\|_{\rm HS}=\|T\|_{\rm HS}$$
preserving adjoints, composition, identities and ordered tensor products.
\end{lemma}
\end{samepage}

\begin{proof}
Denote the replacements of $S,T$ by $S',T'$. For parallel diagrams we have
$$\langle S,T\rangle=\operatorname{Tr}(T^*S)=\operatorname{Tr}((T')^*S')=\langle S',T'\rangle$$
since the trace closes the diagram with nested cups and caps. The corresponding Gram matrices coincide. Hence all linear relations are carried to linear relations in both directions. The operations commute with replacement on diagrams and therefore on their spans.
\end{proof}

For multi-indices let $I^{\rm rev}$ denote reversal of a word. Put $H_k=H^{\otimes k}$ and let $P_k:H_k\to H'_k$ be the map equal to $\theta_{0k}$ on the vectors $\mathcal C(0,k)$ and zero on their orthogonal complement. In particular $P_0=1$. If $T\in\mathcal C(k,l)$ and $T'=\theta_{kl}(T)$ then
$$P_l T=T'P_k$$
Indeed $T$ takes the distinguished subspace to the distinguished subspace, and its adjoint does the same in reverse. Thus $T$ also maps their orthogonal complements into each other. This proves the projection identity and applies equally with identity wires on either side of $T$.

\begin{samepage}
\begin{lemma}[Moment construction]\label{tn:mom}
There is an orthogonal matrix $U=(u_{ia})$ of self-adjoint entries over a nonzero unital $C^*$-algebra with a faithful tracial state $h$ such that for every $T$ as above
$$T' U^{\boxtimes k}=U^{\boxtimes l}T,\qquad (\mathrm{id}\otimes h)(U^{\boxtimes k})=P_k$$
for the maps $P_k$ associated to the replacement of generators.
\end{lemma}
\end{samepage}

\begin{proof}
On the free unital complex $*$-algebra with self-adjoint generators $u_{ia}$, define $h(1)=1$ and
$$h(u_{i_1a_1}\ldots u_{i_ka_k})=(P_k)_{I,A}$$
The projection identity with arbitrary identity wires on the left and right shows that $h$ vanishes on every generator relation $T'U^{\boxtimes k}-U^{\boxtimes l}T$ multiplied on both sides by arbitrary words. We take the relations entry by entry. We verify positivity before passing to the $*$-quotient.

For a given polynomial choose $s$ bounding its word lengths and use $\mathcal H=\bigoplus_{k=0}^s H_k$. Inside $\operatorname{End}(\mathcal H)$ the block matrices with $(l,k)$-block in $\mathcal C(k,l)$ form a unital $*$-algebra $\mathcal D$. Its Hilbert-Schmidt projection $E$ is completely positive. To see this, the amplified projection at any matrix level is again the Hilbert-Schmidt projection onto the corresponding amplified algebra. The projection of a positive matrix is self-adjoint. A nonzero negative spectral projection of its image would belong to the amplified algebra and give negative trace pairing with the original positive matrix, which is impossible. By Lemma~\ref{tn:gram} the blockwise map $\theta$ is a $*$-isomorphism onto the primed algebra. Consequently $\Lambda=\theta E$ is completely positive.

For each $k,l$ bending the input wires gives the isometric bijection
$$T\to\sum_{A,B}T_{B,A}\,v_{A^{\rm rev}}\otimes v_B \quad\text{from }\mathcal C(k,l)\text{ onto }\mathcal C(0,k+l)$$
The inverse attaches caps in the reverse order. Both operations commute with replacement. Take a Hilbert-Schmidt orthonormal basis $(T_\nu)$ of the first space. Write $|v_B\rangle\langle v_A|$ for the map $x\to\langle x,v_A\rangle v_B$, with the scalar product linear in $x$. For words $u_{I,A},u_{J,B}$ of lengths $k,l$ the moment formula now reads
$$
\begin{aligned}
h(u_{I,A}^*u_{J,B})
  &=(P_{k+l})_{(I^{\rm rev},J),(A^{\rm rev},B)}\\
  &=\sum_\nu (T'_\nu)_{J,I}\overline{(T_\nu)_{B,A}} =\Lambda(|v_B\rangle\langle v_A|)_{J,I}\end{aligned}
$$
This matrix over all words of length at most $s$ is the transpose, up to reindexing, of the positive block matrix $[\Lambda(|v_A\rangle\langle v_B|)]_{A,B}$. Positivity of the latter follows by applying the amplified map to the rank-one matrix formed from $\sum_A v_A\otimes v_A$. Transposition preserves positivity. Thus $h$ is positive.

Positivity gives $h(x^*)=\overline{h(x)}$, so the earlier vanishing also holds for the adjoints of the relations, with arbitrary words on either side. The functional descends to the unital $*$-quotient. The cap and cup relations give both orthogonality identities. In the Hilbert space obtained from $h$ by the GNS construction, each generator acts by a contraction since $\sum_i h(x^*u_{ia}^2x)=h(x^*x)$. Hence the representation is bounded, and the vector of the identity has norm one.

Finally the cyclic shift of a vector in $\mathcal C(0,k)$ is obtained by bending its first leg along the exterior. Explicitly, for a vector map $v$ shifting the first index to the end is $(\Omega^*\otimes\mathrm{id}^{\otimes k}) (\mathrm{id}\otimes v\otimes\mathrm{id})\Omega$. This cyclic shift is unitary and its inverse is a power of itself, so it preserves the subspace and its orthogonal complement. It commutes with replacement. Thus $P_k$ intertwines cyclic shifts, and $h$ is tracial. On the norm closure of the GNS image its vector state is faithful. Indeed if $h(x^*x)=0$, then
$$h(y^*x^*xy)=h(xyy^*x^*)\leq\|y\|^2h(xx^*)=0$$
for every $y$, so $x$ annihilates a dense set.
\end{proof}

\begin{samepage}
\begin{theorem}[Reconstruction]\label{tn:main}
Let $f,f'$ be binary factors in the same dimension. For connected trivalent diagrams write $Z_f^{(\infty)}$ for the list in all genera and $Z_f^{(0)}$ for its spherical part. Then
$$Z_f^{(0)}=Z_{f'}^{(0)}\quad\Longleftrightarrow\quad \mathcal U_B(f,f')\ne\emptyset\ \text{for some nonzero unital }C^*\text{-algebra }B$$
and one can require $B$ to admit a faithful tracial state. In arbitrary genus we have
$$\begin{aligned}
Z_f^{(\infty)}=Z_{f'}^{(\infty)}
 &\quad\Longleftrightarrow\quad \mathcal U_{\mathbb C}(f,f')\ne\emptyset\\
 &\quad\Longleftrightarrow\quad A_f\simeq A_{f'}
 \quad\Longleftrightarrow\quad\mathbb C[L_f]\simeq\mathbb C[L_{f'}]
\end{aligned}$$
where the last line concerns abstract complex algebra isomorphisms.
\end{theorem}
\end{samepage}

\begin{proof}
In the planar case Lemma~\ref{tn:mom} gives the required product intertwiner in the rephased bases. Returning to the original bases preserves unitarity. The converse was proved in Theorem~\ref{thm:connector} without using the dimension bound. In the version with crossings, compare coefficients in
$$F'U^{\boxtimes2}=U^{\boxtimes2}F\quad\Longrightarrow\quad u_{ja}u_{ib}=u_{ib}u_{ja}$$
for all $i,j,a,b$. Evaluation at any character of their commutative unital $C^*$-algebra gives a scalar unitary algebra isomorphism. An odd isomorphism extends to the full algebra by identifying the even summands. Any full algebra isomorphism preserves the canonical trace pairing, the product and every contraction. These implications also establish the $2$ abstract isomorphism assertions.
\end{proof}

\medskip
The reconstruction also identifies which unitary symmetries can be recognized by a single crossing.

\begin{samepage}
\begin{corollary}\label{tn:flip}
For a single odd algebra the planar space is
$$\mathcal C(k,l)=\{T:H^{\otimes k}\to H^{\otimes l}: TU^{\boxtimes k}=U^{\boxtimes l}T\text{ for every }U\in\mathcal U_B(f,f)\}$$
where $T$ is scalar and $B$ ranges over all nonzero unital $C^*$-algebras. In particular $F\in\mathcal C(2,2)$ precisely when every such symmetry has commuting coefficients.
\end{corollary}
\end{samepage}

\begin{proof}
Every diagram intertwines by the unit and cap argument of Theorem~\ref{thm:connector}. Conversely use Lemma~\ref{tn:mom} with the $2$ systems equal and the identity replacement, so that $P_j$ is an orthogonal projection. Bending an intertwiner gives a fixed vector of $U^{\boxtimes(k+l)}$. Applying $h$ makes it a vector in the range of $P_{k+l}$. Unbending proves the first statement. For the second use the coefficient form of the flip equation.
\end{proof}

When the singleton colors span $V$ and the form is reduced, Proposition~\ref{sp:diag} makes every unitary automorphism diagonal with commuting coefficients. For instance, in the $n=10$ example following Remark~\ref{sp:stable}, the $49$ singleton colors span all $10$ dimensions.

\begin{samepage}
\begin{theorem}[A single crossing test]\label{tn:handle}
Assume every unitary multiplicative matrix on $A_f$ has commuting coefficients. Express the flip $F$ by a planar combination $S$ and evaluate it as $S'$ on a target $A_{f'}$ in the same spherical class. Then
$$A_{f'}\simeq A_f\quad\Longleftrightarrow\quad \operatorname{Re}\operatorname{Tr}((F')^*S')=N^2$$
where $F'$ is the target flip. The complex trace giving this test is a single linear combination of contractions of genus at most $1$.
\end{theorem}
\end{samepage}

\begin{proof}
Choose an expression $S$ for the ordinary flip as a finite linear combination of planar diagrams by Corollary~\ref{tn:flip}. On the other algebra the same expression gives $S'$. Spherical agreement implies $\|S'\|_{\rm HS}^2=\|F\|_{\rm HS}^2=N^2$. Use the scalar
$$\operatorname{Tr}((F')^* S')$$
Closing each term by nested cups and caps draws it with one crossing. Passing one strand through a handle removes that crossing, so its ribbon genus is at most one. The reductions in the cup identities preserve this bound. More precisely, each closed term is a product of connected contractions. Any closed components already disjoint from the $2$ output and $2$ input wires are spherical and fixed on the equivalence class. If the component containing the crossing splits after suppressing it, the separate components are spherical as well, since each then has a drawing without self-crossings. Thus disconnected terms introduce only fixed scalar factors. The flow formula converts the resulting odd tests to full contractions up to a fixed constant, which can be absorbed using a circle.

The value for the source is $N^2$. The norm identity
$$\|F'-S'\|_{\rm HS}^2=2N^2-2\operatorname{Re}\operatorname{Tr}((F')^*S')$$
shows that equality of real parts to $N^2$ is equivalent to $S'=F'$. In that case Lemma~\ref{tn:mom} intertwines the $2$ ordinary flips, so it produces a commutative solution and hence a scalar isomorphism. Conversely an abstract isomorphism preserves all these evaluations by Theorem~\ref{tn:main}.
\end{proof}

\begin{samepage}
\begin{theorem}[Matrix size from one handle]\label{tn:size}
Under the hypothesis of Theorem~\ref{tn:handle}, identify the grade spaces so that the $2$ associators agree. Write $Q=P'+P$ and $2r=\operatorname{rank}B_Q$. For the same planar expression $S$ for the source flip and its evaluation $S'$ on the target, let $\delta$ be the least positive integer $d$ for which a unitary matrix over $M_d(\mathbb C)$ carries $A_f$ to $A_{f'}$. Then
$$\frac{\operatorname{Tr}((F')^* S')}{N^2} =2^{-2r}=\delta^{-2}$$
Every irreducible realization has size $2^r$. In particular the rank of the difference polar is independent of the chosen linear identification of associators under this hypothesis.
\end{theorem}
\end{samepage}

\begin{proof}
Use first the original bases and the diagonal solution of Theorem~\ref{thm:connector} with entries $D_a$, whose products satisfy $D_aD_b=(-1)^{f(a,b)+f'(a,b)}D_{a+b}$. Intertwining the expression $S$ gives
$$S'(e'_i\otimes e'_j)= (-1)^{B_Q(i,j)}e'_j\otimes e'_i$$
because $D_jD_i=(-1)^{B_Q(i,j)}D_iD_j$. This formula is unchanged in the rephased basis. Character orthogonality gives $\operatorname{Tr}((F')^*S')=N\#\operatorname{rad} B_Q$.

For any solution in the rephased bases the entries $u_{ia}$ are self-adjoint. Indeed the cap relation gives $U^t U=1$ and $U$ is unitary. Comparing entries of $S'U^{\boxtimes2}=U^{\boxtimes2}F$ now gives
$$u_{ia}u_{jb}=(-1)^{B_Q(i,j)}u_{jb}u_{ia}$$
Take an irreducible representation of the algebra generated by these entries. Each square is central and hence scalar. Each row has a nonzero entry by unitarity, which we can normalize to a self-adjoint unitary. Choose rows indexed by a symplectic basis modulo $\operatorname{rad}B_Q$, and denote the resulting unitaries by $X_1,Y_1,\ldots,X_r,Y_r$. Only the $2$ members of each matched pair anticommute. Every row label agrees modulo the radical with a sum of these basis labels. Multiplying an entry of that row by the adjoint of the corresponding word in the chosen unitaries gives an operator commuting with every coefficient, hence a scalar. The chosen unitaries therefore generate the image.

The commuting involutions $X_j$ have a simultaneous eigenvector. Applying the $2^r$ products of distinct $Y_j$ to this vector gives $2^r$ nonzero vectors with different joint eigenvalues. Their span is invariant under all the chosen generators, so irreducibility makes this the whole space. This includes $r=0$, when all entries are scalar. Finally the regular diagonal solution is finite dimensional and splits into irreducible summands, so the bound is attained. Every finite matrix realization is a direct sum of such summands. The trace expression is independent of the grade identification, giving the last assertion.
\end{proof}

\section{Unmarked Fourier sectors}\label{fd:recovery}

We now allow a finite central subgroup $Z$ of a Moufang loop $L$ with quotient $Q=L/Z$. Fix a section $s$ with $s(1)=1$ and write $s(x)s(y)=c(x,y)s(xy)$. Put
$$u_{\chi,x}=\frac{1}{\#Z}\sum_{z\in Z}\overline{\chi(z)}\,\delta_{zs(x)}$$
Character orthogonality gives $u_{\chi,x}u_{\psi,y}=\mathbf1_{\chi=\psi}\chi(c(x,y))u_{\chi,xy}$, and the vectors $\sqrt{\#Z}u_{\chi,x}$ form an orthonormal basis.

Our observations are scalar contractions of the full multiplication tensor. We know $m=\#Z$ and $N=\#Q$ but have no marking of the central characters. Assume $L,L'$ are finite Moufang loops with these parameters and abelian group quotients. We use diassociativity and the inverse property. For a sector $H_\chi$ take the orthonormal basis $e_x$ with product $\chi(c(x,y))e_{xy}$. Use on each algebra $H$ the bilinear pairing $B(a,b)=\operatorname{Tr}(L_{ab})/\dim H$. It is the unit coefficient in $ab$ because every other grade translates without fixed points. The cyclic vertex is $B(ab,c)$ and edges contract against the inverse pairing. Write $Z_L(D)$ and $w_\chi(D)$ for the values in the full algebra and an individual sector. A diagram is a connected trivalent multigraph with cyclic slot orders. Capping its thickened surface gives its genus.

\begin{samepage}
\begin{theorem}[Unmarked sector recovery]\label{fd:sector}
Choose $\mathcal D$ to consist of all spherical diagrams or of all diagrams of unrestricted genus. At fixed $m,N$ we have the correspondence
$$\big(Z_L(D)\big)_{D\in\mathcal D}\qquad\longleftrightarrow\qquad \Big[\,\big(w_\chi(D)\big)_{D\in\mathcal D}:\chi\in\widehat Z\,\Big]$$
where the brackets denote the unordered multiset of sector profiles with repetitions. Each side determines the other.
For the spherical family equality of these data is equivalent to a unitary multiplicative matrix between the full algebras with entries in a nonzero unital $C^*$-algebra. For unrestricted genus it is equivalent to abstract complex isomorphism, and a scalar unitary suffices. In either case a solution can be chosen that matches whole sectors by a permutation.
\end{theorem}
\end{samepage}

\begin{proof}
In the basis $\sqrt m\,u_{\chi,x}$, multiplication is the standalone sector product times $\sqrt m$ within a sector, and zero across sectors. The unit coefficient of $u_{\chi,1}$ is $1/m$, so the bilinear form in this normalized basis is exactly the standalone pairing on each block. Distinct blocks are orthogonal. Hence
$$m^{-v(D)/2}Z_L(D)=\sum_\chi w_\chi(D)$$
where $v(D)$ counts vertices.

Subdivide one edge of each of $2$ diagrams and join the new vertices by a bridge. Joining $2$ boundary intervals adds the genera. Nonzero terms have inverse grades on opposite ends of each edge and product one around each vertex. Multiplying the vertex conditions on one side of the bridge, in the abelian quotient, forces bridge grade one. Its pairing is one. Each new vertex inserts the bilinear pairing on the old edge and cancels one inverse pairing. Thus the sector value of the joined diagram is the product of the $2$ sector values. If $D$ is the join of $D_1,\ldots,D_r$, iteration in the sector sum formula gives
$$m^{-v(D)/2}Z_L(D)=\sum_\chi\prod_{j=1}^r w_\chi(D_j),\qquad g(D)=\sum_{j=1}^r g(D_j)$$
for every nonempty list of allowed diagrams, with repetitions. The empty list gives $m$.

For $2$ candidate multisets choose finitely many coordinates separating their distinct profiles. A linear combination $F$ of these coordinates taking distinct values on distinct profiles exists by avoiding finitely many proper hyperplanes. With $E_0=1$, Newton's identities
$$jE_j=\sum_{i=1}^j(-1)^{i-1} E_{j-i}\sum_\chi F(\chi)^i$$
give the first $m$ elementary symmetric functions. The roots of the corresponding monic polynomial give the $F$ values with multiplicities. Thus the profiles agree up to permutation. Conversely apply the sector sum formula.

To apply reconstruction in Section~\ref{tn:section}, put $\delta_x^\star=\delta_{x^{-1}}$ on the full loop basis and extend conjugate-linearly. Inversion reverses products. Then $B(a,b)= \langle b,a^\star\rangle$ with inner product linear in the first argument. Also $B(ab,c)=B(a,bc)$ since $xy=z^{-1}$ is equivalent to $yz=x^{-1}$ by the inverse property. The involution fixes each central idempotent and restricts to an antiunitary on each block. The same identities hold for the standalone product as its scaling is real. Take an orthonormal basis $(v_i)$ fixed by $\star$, obtained from the real fixed space. Its pairing is the ordinary bilinear dot product and its cup is $\Omega=\sum_i v_i\otimes v_i$. The trilinear coefficients are cyclic and interchanging the first $2$ entries conjugates them. For multiplication $\mu$ this gives
$$\mu^*=(1\otimes\mu)(\Omega\otimes1),\qquad \mu\Omega=(\dim H)\,1_H$$
For the latter identity the inverse pairing in the original basis pairs every grade with its inverse times the reciprocal phase. The resulting product is always the unit.

All closed ordered expressions in multiplication, cup, cap and their adjoints therefore reduce to spherical trivalent contractions and circles. If flips are admitted, keep the cyclic vertex orders and join the prescribed ends to obtain arbitrary ribbon contractions. The Gram and moment lemmas in Section~\ref{tn:section} apply to precisely these generators. They give a unitary multiplicative matrix for each matched pair, scalar when the flip is included. Use separate legs of the finite spatial tensor product of the coefficient algebras and take the direct sum of the matched matrices. The common scaling $\sqrt m$ cancels.

Conversely a multiplicative unitary fixes the unit, since left multiplication by its image fixes all columns. It preserves the cap $1_H^*\mu$ and its adjoint. Ordered composition therefore preserves every spherical contraction. An abstract algebra isomorphism preserves the intrinsic trace pairing and every contraction in arbitrary genus.
\end{proof}

\begin{samepage}
\begin{remark}
For spherical diagrams the argument extends to any group quotient. A flow on the sphere is a flat labeling of the edges of the dual triangulation. The oriented triangle relations and inverse edge labels give the edge-path presentation of the trivial fundamental group. The product along a path thus depends only on its endpoints. Write $x_a$ for the product from a fixed base face to $a$. The dual edge from $a$ to $b$ has grade
$$u_{ab}=x_a^{-1}x_b,\qquad u_{aa}=1$$
so every bridge still has grade one, since it has the same face on each side. The abelian assumption in unrestricted genus ensures this last conclusion even for nontrivial holonomy.

\end{remark}
\end{samepage}

Does knowing the quotient group up to isomorphism suffice for recovery in arbitrary genus? The answer is negative even if we keep the loop itself fixed. Changing the central subgroup then leaves every full contraction unchanged.

Suppose $Z\subset K$ are central with $[K:Z]=2$. Each character of $Z$ has $2$ extensions to $K$, say $\chi,\chi\lambda$, where $\ker\lambda=Z$. Write $w^K_\chi$ for a sector value with respect to $K$. A sector for $Z$ splits as the direct sum of the $2$ sectors for $K$ corresponding to these extensions. Indeed their central idempotents add to the original one by character orthogonality. In orthonormal coordinates the $2$ products acquire the common factor $\sqrt{\#K/\#Z}=\sqrt2$, by the normalization in Theorem~\ref{fd:sector}. Thus for a connected diagram $D$ we have
$$w^Z_{\chi|_Z}(D)=2^{v(D)/2}\big(w^K_\chi(D)+w^K_{\chi\lambda}(D)\big)$$
since the pairing is unchanged. The issue is which characters get paired.

\begin{samepage}
\begin{theorem}[Two central subgroups]\label{fd:two}
There is a nonassociative Moufang loop $L$ of order $128$ with $2$ central subgroups $Z_1,Z_2$ of order $4$ such that
$$L/Z_1\simeq L/Z_2\simeq D_8\times\mathbb F_2^2$$
where $D_8$ is the dihedral group of order $8$. The multisets of sector values on the toroidal theta graph are
$$
\begin{array}{|c|rrrr|}\hline
Z_1&640&448&160&160\\
Z_2&640&352&256&160\\ \hline
\end{array}
$$
although all spherical sector profiles agree up to permutation.
\end{theorem}
\end{samepage}

\begin{proof}
Take $K=\mathbb F_2^3$, $V=\mathbb F_2^4$ and on $K\times V$ put
$$(s,x)(t,y)=(s+t+f(x,y),x+y)$$
with the factor
$$f(x,y)=(x_1y_2,\ x_3y_4,\ x_1x_2y_3+x_1x_3y_2+x_2x_3y_1)$$
whose first $2$ components are bilinear. The third has coboundary the determinant on the first $3$ coordinates. Thus the calculation of Section 1 applies coordinate by coordinate and gives a nonassociative Moufang loop. Put $Z_i=\{s\in K:s_i=0\}$ for $i=1,2$. Keeping only the $i$-th central bit leaves a pair of generating involutions whose product has order $4$, and $2$ independent central grade directions. This gives the stated quotients. The spherical assertion follows from the preceding remark.

Write $W_{abc}=w^K_{abc}(\Theta)$ for the character with bits $a,b,c$. Its square exponent is $a x_1x_2+b x_3x_4+c x_1x_2x_3$. The theta sum of Section 7 gives
$$
\begin{array}{|c|rrrr|}\hline
(a,b)&(0,0)&(1,0)&(0,1)&(1,1)\\ \hline
W_{ab0}&256&64&64&16\\
W_{ab1}&112&112&64&16\\ \hline
\end{array}
$$
Indeed when $c=0$ the polar has rank $2a+2b$. For $c=1$ and $b=0$ the exponent $x_1x_2(x_3+a)$ is supported at one point in the first $3$ coordinates, giving $4\cdot28$. For $b=1$ summation over the fourth coordinates of both inputs forces both third coordinates to vanish, removing the cubic term. Pairing along the first or the second bit and multiplying by $2$ now gives the $2$ rows of the theorem.
\end{proof}

In both cases $Z_L(\Theta)=4\cdot1408=5632$. The program \texttt{sectors.py} checks the counts directly. The order $128$ is sharp even if we allow arbitrary central subgroup orders and arbitrary diagrams.

\begin{samepage}
\begin{proposition}
Let $L$ be a finite nonassociative Moufang loop with $\#L<128$. For central subgroups $Z_1,Z_2$ with isomorphic group quotients we have
$$\big[\,w^{Z_1}_\chi:\chi\in\widehat Z_1\,\big]=\big[\,w^{Z_2}_\psi:\psi\in\widehat Z_2\,\big]$$
as multisets of profiles in unrestricted genus.
\end{proposition}
\end{samepage}

\begin{proof}
We may assume the subgroups distinct and the quotients nonabelian by Theorem~\ref{fd:sector}. Put $J=Z_1\cap Z_2$, $K=Z_1Z_2$ and $r=[Z_i:J]$. All associators lie in $J$, so
$$\#K=r^2\#J\ge8,\qquad \#(L/K)<16$$
and the group $L/K$ needs at least $3$ generators. Indeed $2$ lifts generate a group by diassociativity, and adjoining central elements preserves associativity.

The only such group is $\mathbb F_2^3$. To see this, every nonidentity element has order at most $3$, since its cyclic subgroup must admit at least $2$ strict enlargements. An element of order $3$ would force group order $12$. Two distinct subgroups of order $3$ would generate the group, since a group of order $6$ has only one. A unique subgroup of order $3$ has centralizer of index at most $2$, giving a commuting involution and hence an element of order $6$. Thus the group has exponent $2$, as claimed.

Write $V=L/K$ and use a normalized factor $f:V^2\to K$. The associator in additive notation is
$$A(x,y,z)=f(x,y)+f(x+y,z)-f(y,z)-f(x,y+z)$$
and vanishes on dependent triples by diassociativity and centrality. Expansion using $A(x,x,t)=0$ gives $A(x,x+y,z)=-A(x,y,z)$. Moufang gives $A(x+y,z,x)=A(x,y,z)$. Replacing $y$ by $x+y$ in the latter gives
$$A(y,z,x)=-A(x,y,z)$$
so $3$ cyclic shifts give $2A=0$. Hence $A$ is invariant under cyclic shifts and the addition $y\to y+x$. Cyclic conjugation gives the other $2$ cyclic additions, and commutators give the $3$ reverse additions. Together these generate all binary basis changes. Thus $A$ is the volume times a fixed element of order $2$ in $J$. Now $\#K<16$ and $\#J$ is even, forcing $\#J=r=2$.

Put $C(x,y)=f(x,y)-f(y,x)$. This commutator has order dividing $2$ since squares are central and each pair generates a group. Expanding the factors gives
$$C(x+y,z)-C(x,z)-C(y,z)=A(x,y,z)-A(x,z,y)+A(z,x,y)=A(x,y,z)$$
by the volume formula. Write $\chi(A)=(-1)^{a_\chi\det}$ and $\chi(C)=(-1)^{C_\chi}$ for $\chi\in\widehat K$. With $P_o$ the indicator of the nonzero grades, the form
$$b_\chi=C_\chi+a_\chi B_{P_o}$$
is alternating bilinear, since the third polar of $P_o$ is the volume.

The sector profile depends only on $a_\chi$ and whether $b_\chi$ vanishes. Indeed all nonzero alternating bilinear forms in dimension $3$ have rank $2$ and are equivalent. Every basis change preserves $P_o$. Once the commutators and associators agree, the ratio of the phase factors is a symmetric circle-valued cocycle. The square root argument of Lemma~\ref{lem:gauge} splits it, giving a unitary algebra isomorphism.

For each $i$ let $\lambda_i$ be the nontrivial character of $K/Z_i$. We have $a_{\lambda_i}=0$ and $b_{\lambda_i}\ne0$ because $L/Z_i$ is a nonabelian group. Thus within each fixed value of $a_\chi$, pairing $\chi$ with $\chi\lambda_i$ adds the nonzero form $b_{\lambda_i}$ to $b_\chi$. Every zero is paired with a nonzero, and all remaining pairs have $2$ nonzero forms. The numbers of the pair types are therefore independent of $i$. The splitting formula gives the same multiset of entire profiles.
\end{proof}

\section{Finite tests and truncated profiles}

How many copies of a test graph should one join? A single sector value gives a scalar, and joining $j$ copies gives its $j$th power. If the set of possible values is known, the number of powers needed can be smaller than the order $m$ of the kernel.

\begin{samepage}
\begin{corollary}[A finite observation scheme]\label{fd:finite}
Assume $Q=\mathbb F_2^n$, $Z$ is elementary abelian, and every scalar factor obtained by a central character has alternating trilinear coboundary. Suppose each resulting trilinear form, modulo its radical, splits as a sum of forms of dimensions at most $9$. Let $D_j$ join $j$ copies of the $28$-vertex graph $D_{\rm sph}^+$ by bridges. The values
$$m^{1-15j}Z_L(D_j)=\sum_{\chi\in\widehat Z} w_\chi(D_{\rm sph}^+)^j,\qquad 1\le j\le m$$
determine the multiset of linear equivalence classes of the sector associators and thus the full spherical profile. For $n\le9$ it suffices to use $j\le\min(m,348)$. Each $D_j$ has $30j-2$ vertices.
\end{corollary}
\end{samepage}

\begin{proof}
The single graph has value $N^6I(A)$ in each sector in the notation of Section~\ref{sp:section}. Its separation theorem for direct sums uses the multiplicative independence certificate established above. The bridge rule gives exactly the power sums, so apply Newton's identities. For $n\le9$ we can extend each form to dimension $9$ by adjoining radical directions. By Theorem~\ref{thm:nine} there are at most $349$ candidate values, including the value of the zero form. For distinct candidate values $x_1,\ldots,x_s$ with multiplicities $n_i$ the power sums give
$$p_j=\sum_{i=1}^s n_i x_i^j\quad(0\le j<s),\qquad p_0=m$$
where the zeroth row consists of ones. If $m>348$, this square Vandermonde system recovers all multiplicities from degrees zero through at most $348$. The face formula in Section~\ref{sec:planar} gives every spherical evaluation from the resulting forms. Each joining adds $2$ vertices.
\end{proof}

\begin{samepage}
\begin{example}
Let $Z=\mathbb F_2^2$, $Q=\mathbb F_2^3$, with central factor $(f_o,0)$ for an octonion sign factor $f_o$. $2$ characters give the zero associator and $2$ give the volume. On the spherical tetrahedron the respective single-sector values are $512$ and $176$, by summing over the radicals of the contractions at each grade. For one and $2$ copies the rescaled full values are
$$2\cdot512+2\cdot176=1376,\qquad 2\cdot512^2+2\cdot176^2=586240$$
by the power sum formula. This test retains multiplicities but forgets the names of the characters. In general the recovered matching of characters need not preserve their group law.
\end{example}
\end{samepage}

When the genus is bounded, a join spends the sum of the genera of its factors. Spherical tests can therefore be used as often as needed to separate the planar classes.

\begin{samepage}
\begin{corollary}[Truncated profiles]
Under the abelian quotient hypotheses of Theorem~\ref{fd:sector}, let $b$ be the largest multiplicity of a planar sector profile of $L$. Write $Z_L^{(h)},w_\chi^{(h)}$ for the lists through genus $h$, and $Z',w'_\psi$ for the central subgroup and sector values of $L'$. Then
$$Z_L^{(bg)}=Z_{L'}^{(bg)}\quad\Longrightarrow\quad [\,w_\chi^{(g)}:\chi\in\widehat Z\,]=[\,{w'}_\psi^{(g)}:\psi\in\widehat{Z'}\,]$$
as multisets for every integer $g\ge0$.
\end{corollary}
\end{samepage}

\begin{proof}
First recover the planar multiset as in Theorem~\ref{fd:sector}. Choose a linear combination of finitely many planar tests separating its distinct elements. Lagrange interpolation realizes the indicator of each planar class as a polynomial in this combination. For a class of size $k$ multiply its indicator by the $j$-th power of any linear combination $F$ of tests of genus at most $g$, for $1\le j\le k$. Writing $C$ for the class, this recovers the power sums
$$\sum_{\chi\in\widehat Z}\mathbf 1_C(\chi)F(\chi)^j=\sum_{\chi\in C}F(\chi)^j,\qquad 1\le j\le k$$
since bridge joins for each monomial cost at most $jg\le bg$ handles. Newton's identities give the multiset of $F$-values within the class. Choose $F$ separating the finitely many distinct truncated profiles on the union of the $2$ lists. This determines the desired matching. The argument does not label the character group.
\end{proof}

\section{Limits of recognition}

The diagram $D_{\rm sph}^{+}$ separates arbitrary sums of small blocks. To see the limitation of a fixed diagram on general forms it suffices to compare the range of its integer values with the number of orbits.

\begin{samepage}
\begin{proposition}\label{sp:lower}
If a fixed list of spherical graphs with $v_1,\ldots,v_k$ vertices distinguishes all alternating associator classes in dimension $n$, then
$$\sum_{j=1}^k\log_2\big(1+2^{n(1+v_j/2)}\big) >\binom n3-n^2$$
Here each graph is connected and has at least one vertex. In particular $D_{\rm sph}^{+}$ alone fails on the full family for every $n\ge13$.
\end{proposition}
\end{samepage}

\begin{proof}
Each alternating form occurs by the explicit monomial construction of Remark~\ref{rem:eight}. Each class contains at most $\#\mathrm{GL}(n,2)$ forms. Theorem~\ref{thm:flow} gives at most $1+N^{1+v_j/2}$ possible values for the $j$-th graph. Thus separation requires
$$\prod_{j=1}^k(1+N^{1+v_j/2})\ge\frac{2^{\binom n3}}{\#\mathrm{GL}(n,2)}>2^{\binom n3-n^2}$$
which proves the inequality on taking logarithms. For the specific diagram, $1\le I(A)\le N^9$ since $q\le N$, $u\le N^3$ and there are at most $N^2$ pairs. For $n\ge13$ we have $\binom n3-n^2\ge 9n$. The strict class-count bound forces a collision.
\end{proof}

For general reduced forms, is the implication
$$Z_f^{(0)}=Z_{f'}^{(0)}\quad\Longrightarrow\quad A\sim A'$$
valid in every dimension? The single $28$-vertex test necessarily has collisions from dimension $13$ by Proposition~\ref{sp:lower}. This leaves open the power of the entire spherical family. When the span $H$ of identified grades has codimension $3$, the remaining case requires complete sign cancellation, $A(R,H,V)\ne0$, $\dim(L(V)/L(H))=3$, $\dim R\ge3$, and failure of both character tests at the end of Section 6. It is unknown here whether all these failures can occur for the available pins. In higher codimension one must also match the data on intersecting $3$-dimensional quotient subspaces.

A different question is whether every operator-valued equivalence in Theorem~\ref{tn:main} admits finite matrix coefficients. This is true for equal associators by the regular construction. Theorem~\ref{tn:size} gives an exact size test under the commutativity hypothesis on the source symmetries. For a common associator one can minimize the rank of the polar difference over all linear alignments. When does such an alignment give the least possible matrix size?

\section{Computational checks}

The programs are available on the authors' GitHub pages. Run \texttt{python3 -B check.py} with Python 3.11, NumPy, one BLAS thread and assertions enabled. Compare the output with \texttt{verified.txt}.

The programs \texttt{planar8.py} and \texttt{planar9.py} compute the integers in \texttt{planar8.txt} and \texttt{planar9.txt}. The driver compares the lengths of both lists with the orbit counts from \texttt{burnside.py}, recorded in \texttt{burnside.txt}. For all $349$ supports in dimension $9$, \texttt{gpu9.py} on the CPU convolves directly and tests $A(x,y,-)=0$ on all $512^2$ ordered pairs. The results agree with binary elimination and the Walsh transform. The archived CUDA calculation in \texttt{gpu9.json} covers the first $348$ supports. With CuPy and a compatible NVIDIA device, \texttt{python3 -B check.py -{}-cuda} also checks all $349$ on the GPU.

The program \texttt{sphere\_sums.py} recomputes the small indecomposable list, the $2$ divisor rounds and the singleton examples in dimensions $10$ through $13$. The program \texttt{pinned\_three.py} checks the pair-distribution argument of Theorem~\ref{sp:three} for maps $B$ to a binary plane. For each rank of $\ell$ the $64$ maps give the counts
$$\begin{array}{|c|rrrr|}\hline
\operatorname{rank}\ell&0&1&2&3\\ \hline
\#\text{ distributions}&5&11&28&64\\ \hline
\end{array}$$
with each distribution corresponding to one orbit under the stabilizer of $\ell$. The second verification, \texttt{lift\_characters.py}, enumerates all symmetric pairings on a $3$-dimensional binary space with values in a binary plane. These verifications concern finite lists of forms and maps. The arguments in arbitrary dimension use the structural results above.

For Theorem~\ref{fd:two} run \texttt{python3 -B sectors.py} separately. The program checks the Moufang identity and the associator on all $4096$ grade triples and the quotient isomorphism on $1024$ pairs. It sums the character of the commutator of the lifts over commuting pairs in each quotient. Indeed the $2$ theta vertices with identical cyclic orders require the quotient grades to commute, and reversing the edges leaves precisely this central commutator. The output in \texttt{sectors.txt} agrees with the sums obtained by pairing characters.

\begingroup
\linespread{1}\small\raggedright

\endgroup

\medskip
\noindent
\begin{minipage}{\linewidth}
\noindent TB: Researcher, Cergy. \href{https://github.com/teobanica}{github.com/teobanica}, \href{mailto:teo.banica@gmail.com}{teo.banica@gmail.com}\\
SPM: Researcher, Medellin. \href{https://github.com/sapinedamo}{github.com/sapinedamo}, \href{mailto:sapinedamoscience@gmail.com}{sapinedamoscience@gmail.com}
\end{minipage}
\end{document}